\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,enumitem,array,booktabs}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{problem}{Research Problem}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Hh}{\mathbb H}
\newcommand{\Oo}{\mathbb O}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\J}{\mathcal J}
\title{Jordan Algebras and Spin Factors:\\
Structure, Representation, Exceptional Geometry and Quantum Models}
\author{Joaquim Reizi Higuchi\\[3pt]\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{25 December 2026, v0.6.3; private author-approval draft}
\begin{document}
\maketitle
\begin{abstract}
This survey compares ordinary Jordan algebras, Euclidean Jordan
algebras, JB- and JBW-algebras and related triple systems. We
develop the algebraic structure, representation, identities and
classification, and distinguish them from cone, probability and
measurement properties. Separate chapters treat states, transitions,
measurements, composites and quantum information. We incorporate
a finite-dimensional sequential phase classification, a bounded-width
transport result for fixed local representations, and an exact
transition-faithful exceptional triple-frame construction with a
finite multiplication certificate. The relevant restrictions and
private proof status are explicit. Eighty specialist primary articles
are examined at the level of particular definitions, theorems and
proof mechanisms, alongside historical background.
\end{abstract}
\noindent\textbf{MSC 2020:} 17C10, 17C20, 17C27, 17C65, 81P15, 81P16.\\
\textbf{Keywords:} Jordan algebra; spin factor; Albert algebra;
special identities; Euclidean Jordan algebra; quantum measurements.
\tableofcontents
\section{Historical orientation and the levels of the theory}
The Jordan product on observables was devised by Jordan, von Neumann and
Wigner in 1934 \cite{JNW}, in part to separate the symmetric multiplication
of observables from the full associative algebra of complex operators.
Its modern mathematical descendants include ordinary Jordan algebras over
arbitrary fields, ordered finite-dimensional Euclidean Jordan algebras (EJAs),
real Jordan Banach algebras (JB-algebras), their dual JBW-algebras, and
complex Jordan triple systems. These structures overlap, but they do
not have the same notions of positivity, completeness, representation,
or morphism.

For quantum foundations the finite-dimensional EJA has a particularly
transparent role: its cone of squares is homogeneous and self-dual and
a spectral decomposition generalizes that of a Hermitian matrix.
The real, complex and quaternionic Hermitian cases, rank-two spin
factors, and the exceptional Albert algebra are all present. The Albert
model differs sharply from associative realizations even though it
has a well-defined spectral probability calculus. Pairwise transition
probabilities can fail to see this difference, while a finite computation
of Jordan products can detect it. This is the principal thread of
the present survey.

We compare the algebraic identity and grading theory with the ordered
representation theory, and then with finite measurement data and
operator realizability. The standard algebraic subjects are treated
separately from the five operational chapters on states, probability,
measurement, composites and quantum information. As in other
specialist surveys, results have explicit hypotheses, and results in
a related signature (a triple system, a graded algebra, a partial
effect interval) are not silently identified with ordinary Jordan
identities. The bibliography is based on targeted inspection of
the technical passages of eighty specialist primary works; historical
and textbook references are additional.

\section{Axioms, powers, quadratic maps, and variants}
Throughout the ordinary algebraic part let the base field have
characteristic different from two, and explicitly impose characteristic
zero when multilinearization or representation calculations require it.
A Jordan algebra is a vector space with commutative bilinear product
$x\circ y$ satisfying
\[
(x^2\circ y)\circ x=x^2\circ(y\circ x).
\]
With $L_x(y)=x\circ y$, this is $[L_x,L_{x^2}]=0$.
The product is not generally associative. For an associative algebra
$\mathcal A$, the symmetric product $(xy+yx)/2$ satisfies the identity:
both sides expand to
\[
\tfrac14(x^2yx+yx^3+x^3y+xyx^2).
\]
A Jordan algebra is \emph{special} if it embeds into some associative
algebra with this product. This is an embedding property, not simply
an unconditional identity. The Albert algebra is the canonical
finite formally real exceptional example.

For an idempotent $p$ the Peirce decomposition has eigenspaces of $L_p$
for eigenvalues $0,1/2,1$. This may be seen by linearizing the Jordan
identity at $p$: for all $y$,
\[
[L_{p},L_{2p\circ y}]+[L_y,L_p]=0.
\]
Application to $p$ yields
$2L_p^3-3L_p^2+L_p=0$, with three distinct roots over the real field.
Consequently the $0,1/2,1$ spaces give a direct decomposition.
In an EJA the decomposition is orthogonal for an associative
inner product. The Peirce fusion rules follow from further
linearizations and determine which corners of a product vanish.
For example the Peirce $0$ and $1$ subalgebras multiply to zero.
The quadratic representation
\[
U_x=2L_x^2-L_{x^2}
\]
is of central importance. In a special algebra it is $U_x(y)=xyx$.
It satisfies the fundamental identity
$U_{U_x y}=U_xU_yU_x$ and $U_1=\mathrm{id}$. In an EJA,
$U_x$ maps the cone of squares into itself and is invertible when $x$
is invertible. For an idempotent, it is the projection onto the
Peirce-$1$ subspace, since its eigenvalues are $2\lambda^2-\lambda$
at the three Peirce values.

Operator commutation means $[L_x,L_y]=0$, not $x\circ y=y\circ x$,
which holds automatically. Van de Wetering \cite[Thms.~3.12--3.13]{J-Commute}
shows that in a JB-algebra operator-commuting elements generate a
mutually operator-commuting associative subalgebra, and that for
positive $a,b$ operator commutation is equivalent to
$U_a b^2=U_b a^2$. The real Banach structure is important: in an
arbitrary Jordan algebra operator commutation can behave less
regularly under powers. In particular an argument using joint
spectral diagonalization must first justify the commutation premise.

Other identities arise in related signatures. Jordan dialgebras
are two-operation descendants of associative dialgebras.
Bremner \cite[Thms.~6,7]{J-QuasiDef} gives the degree-three and
degree-four defining phenomena (right commutativity, quasi-Jordan
identity and associator derivation). Bremner--Peresi \cite[Thm.~53]{J-Quasi}
then detect new degree-eight identities by expansion matrices and
symmetric-group modules. Voronin \cite[Thms.~23,26,28]{J-Dialgebra}
relates special identities and free two-generator phenomena in
dialgebraic signatures to ordinary Jordan results. Bagherzadeh,
Bremner and Madariaga \cite[Thms.~4.9,6.3]{J-Trialgebras} study
identities through arity four for Jordan trialgebras and post-Jordan
algebras, with higher arity calculations. These exact statements
do not provide new ordinary Jordan axioms or establish the same
degree bounds for arbitrary signatures.

Elduque--Labra \cite[Thm.~3.2]{J-Baric} demonstrate another
distinction: certain baric algebras satisfy identities that force
their unitizations to be Jordan via explicit gametization maps.
The baric multiplicative weight is not a quantum probability
state. Zusmanovich \cite{J-MockLie} considers commutative algebras
with the Jacobi identity, a quite different Jordan subclass
under characteristic restrictions. Their nilpotent exceptional
examples cannot be transferred to formally real algebras,
where sums of squares impose strictly different constraints.

\section{Typical models, cones, and rank}
An EJA is a real finite-dimensional unital Jordan algebra with a
positive definite associative inner product. Equivalently its
ordinary algebra is formally real: $\sum_i x_i^2=0$ forces every
$x_i=0$. The cone of squares $J_+$ is closed, pointed and generating.
It is self-dual under a suitable associative inner product and
homogeneous, as follows from positivity of the invertible
quadratic representations. The Koecher--Vinberg theorem supplies
the converse from a symmetric cone with specified order unit.
The distinction between an ordinary real algebra and an EJA
is therefore not cosmetic.

The simplest models are $\R$ and finite products of copies of
$\R$; their positive cones are orthants, multiplication is
coordinatewise, and the order is a Boolean-like classical
coordinate order. Matrix EJAs $H_r(\R),H_r(\C),H_r(\Hh)$ consist
of Hermitian matrices with the symmetric product. Their quadratic
representations recover $xyx$ in the corresponding associative
algebra. The compact exceptional $H_3(\Oo)$ is the 27-dimensional
Albert algebra with the binary symmetric product (well-defined
without associating three octonion factors). It is a rank-three
EJA but not special. For octonions, distinction of alternativity
from associativity is essential; Baez \cite{Baez} gives a useful
background account, with explicit composition structure. Dray--Manogue
\cite{J-AlbertEigen} give a primary analysis of the characteristic
cubic and eigenprojector formulas using the Freudenthal product.
In particular the Jordan cube is $x^2\circ x$, not an arbitrary
associatively interpreted matrix cube.

The spin factor $V=\R\oplus\R^d$ has
\[
(s,x)\circ(t,y)=(st+\langle x,y\rangle,sy+tx),\qquad 1=(1,0).
\]
A direct check verifies the Jordan identity: $L_{(s,x)}$ acts by
\[
\begin{pmatrix}s&x^{\mathsf T}\\ x&sI_d\end{pmatrix}
\]
on column vectors. Since $(s,x)^2=(s^2+\|x\|^2,2sx)$,
$L_{(s,x)^2}=2sL_{(s,x)}+(\|x\|^2-s^2)I$, hence they commute.
For $x\ne0$, the primitive idempotents in its spectral decomposition
are $p_\pm=(1,\pm x/\|x\|)/2$ and the corresponding eigenvalues
$s\pm\|x\|$. Thus its cone is the Lorentz cone $s\ge\|x\|$.
The rank is two even when the dimension of $V$ is large. In
particular $H_2(\R),H_2(\C),H_2(\Hh)$ are spin factors with vector
dimensions $2,3,5$ respectively, not separate simple types in the
classification. The one-vector-coordinate spin factor is
$\R\oplus\R$ and is not simple.

\begin{center}
\begin{tabular}{lccp{.29\linewidth}}\hline
Simple EJA & rank & real dimension & speciality\\\hline
$\R$ &1&1& associative\\
$H_r(\R)$, $r\ge3$ & $r$ & $r(r+1)/2$ & special\\
$H_r(\C)$, $r\ge3$ & $r$ & $r^2$ & special\\
$H_r(\Hh)$, $r\ge3$ & $r$ & $r(2r-1)$ & special via complex representation\\
$\R\oplus\R^d$, $d\ge2$ &2&$d+1$& special via Clifford matrices\\
$H_3(\Oo)$ &3&27& exceptional\\\hline
\end{tabular}
\end{center}
This table is an established classification, not an open problem.
The low-rank coincidence is important when evaluating representation
dimension versus intrinsic Jordan rank.

\section{Subalgebras, embeddings, inner ideals and special envelopes}
A Jordan subalgebra is a linear subspace closed under the product.
A unital subalgebra includes the ambient unit; a Peirce-$1$
subalgebra has its own unit $p$ and is generally not unital in
this sense. A Jordan embedding should preserve linear combinations
and products and be injective; in real finite-dimensional EJA
settings with their canonical positive cones, a unital order
isomorphism in the appropriate setting is also a Jordan
isomorphism. But a mere order embedding of a selected finite set
of projections, or a probability-preserving finite-diagram map,
need not preserve products or all linear relations.

An inner ideal is a linear subspace $I$ satisfying $U_x(J)\subseteq I$
for all $x\in I$. The range of $U_p$ for any idempotent is an example;
for matrices it is the supported corner. It need not be an algebra
ideal in the usual bilinear sense. A projection $p$ in a simple
matrix EJA produces a generally proper inner ideal. By contrast
a Jordan ideal $I$ satisfies $x\circ y\in I$ whenever $x\in I,y\in J$;
a simple algebra has no proper nonzero such ideals.
This distinction underlies geometric representation:
Bertram \cite[Thm.~3.6.1]{J-Bertram} identifies inner ideals with
intrinsic subspaces of generalized projective geometries through
the Jordan functors. The category-level equivalences are subject
to the paper's pointedness, connectedness and ground ring hypotheses.

For a special EJA, an associative envelope can be useful, but
the envelope generally contains extra observables. In particular
speciality does not imply universal reversibility (closure under
symmetrized associative words in every faithful representation).
The complex triple analogue of universal reversibility is treated
by Bunce--Timoney \cite[Thm.~4.7]{J-BunceUR}: the obstruction is a
triple quotient onto certain higher-dimensional Hilbert or spin
factors. Their subsequent TRO and operator-space uniqueness
results use the correct triple signature; the spin-factor
dimension conventions for complex JB*-triples must not replace the
real dimensions in the EJA table.

A strong embedding of an entire probabilistic model includes both
state and effect maps, not just embedding finitely many labels.
Garner--M\"uller \cite{J-EmbedGPT} show under their unrestricted
GPT embedding definition that precisely special Euclidean Jordan
models embed into finite-dimensional quantum theory. Their
argument uses a minimal embedding, order structure, and the
Jordan range of an associated positive projection. This rules out
the full Albert probabilistic model under those assumptions.
It leaves finite transition-faithful reducts possible, as the
explicit constructions below demonstrate.

\section{Morphisms, automatic additivity, congruences and quotients}
For an ordinary Jordan algebra over a fixed field, a homomorphism
is linear and product-preserving. A congruence is determined by
an ideal (the zero class) and the quotient has the induced
linear structure and product. Indeed if $x-x'\in I$ and $y-y'\in I$,
then $x\circ y-x'\circ y'=(x-x')\circ y+x'\circ(y-y')\in I$.
The quotient projection is therefore well-defined, and Jordan
identities pass to the quotient by substitution. The positive
order and completeness are not merely algebraic quotient data:
if one works with JB-algebras, closed ideals and the quotient
norm must be specified. In the finite-dimensional EJA classification
ideals are direct sums of simple factors and quotienting removes
factors; no exotic nonsemisimple quotient occurs in that class.
In particular a finite-dimensional EJA cannot be obtained as a
nontrivial nilpotent radical extension within the same class.

A Jordan multiplicative map not assumed additive is a separate
subject. Gogi\'c--Toma\v{s}evi\'c \cite[Thm.~1.1]{J-Multiplicative}
classify such self-maps of full matrix Jordan algebras over
fields of characteristic not two: apart from constant cases,
they are additive injections implemented by a field endomorphism
and similarity, possibly with transpose. They exhibit boundaries
in other matrix/operator settings. Cifrek--Gogi\'c--Gulam
\cite[Thm.~1.3]{J-SpinMult} prove automatic additivity of
$\phi-\phi(0)$ for maps from spin factors into arbitrary
Jordan rings precisely under their bilinear-form rank condition.
The proof employs a multiplication semigroup capable of sending
a chosen independent pair to any prescribed pair. This supplies
a genuinely algebraic mechanism for additivity, rather than a
hidden smoothness assumption. It is not a claim that every
effect-order map is additive.

A linear positive map preserving the unit may not be a Jordan
homomorphism: the depolarizing map
$x\mapsto\operatorname{tr}(x)1/r$ on a rank-$r$ EJA sends
primitive projections to unsharp scalar effects. It cannot
preserve squares of those primitives when $r>1$. St{\o}rmer
\cite{J-StormerRank} shows a strong rank-projection preservation
hypothesis for positive unital maps on $B(H)$ forces a rigid form
in the setting of his theorem; such rank data are far stronger
than mere positivity. Conversely positive unital order
automorphisms of a JB cone with order-unit preservation are
Jordan maps in the standard order characterization. These
differences explain why order positivity and multiplication
preservation require distinct tests.

Derivations supply an infinitesimal morphism theory. A derivation is
linear with $D(x\circ y)=Dx\circ y+x\circ Dy$. For semisimple
finite-dimensional Jordan algebras under the assumptions of
Carotenuto--Dabrowski--Dubois-Violette \cite{J-Differential},
derivations are generated by associators as inner derivations;
the paper also develops modules and differential forms.
Kaygorodov \cite[Thm.~7]{J-Delta} considers $\delta$-derivations,
where the right side is multiplied by $\delta$, obtaining the
stated scalar half-derivation classification in simple finite
algebras over algebraically closed fields. This is not a substitute
for the derivation or automorphism group of a real compact EJA.

\section{Generation, free algebras and presentations}
Ordinary free Jordan algebras exist as quotients of free
commutative nonassociative algebras by the ideal generated by
Jordan identities and their substitutions. The free special
Jordan algebra on the same generators is the subalgebra
generated in the free associative algebra with symmetric
product. The canonical map from the former to the latter tests
special identities. By Shirshov--Cohn, the free Jordan algebra
on two generators is special. The distinction between three
arbitrary elements and three projections is important.

Roelands--Tiersma \cite[Thms.~1.1--1.3]{J-ShirshovJB} sharpen
the usual JB version of Shirshov--Cohn: a JB algebra generated
by the union of two associative Jordan subalgebras is a JC
algebra; even generation by three projections (with unit if
needed) implies speciality. Their proof reduces to exceptional
representations and analyzes possible generating sets in the
Albert algebra. The free unital JB-algebra on two projections
has an explicit representation by continuous $M_2(\R)_{\rm sa}$
paths on $[0,1]$ diagonal at the endpoints. This is a
normed ordered result, not a presentation of the universal
ordinary algebra in arbitrary characteristic. Still it
provides a particularly useful sharp-generator lower bound for
finite exceptional diagrams.

A finite presentation has several possible meanings. If it consists
of polynomial equations, quotient by the generated ideal.
If it specifies a partial diagram of named projections and
orthogonal sums, the generator constraints include positivity
and order and not just polynomial products. If it fixes
named pairwise transition probabilities, these are scalar
trace equations and may not detect unrecorded linear
dependencies. The question of faithful realization of the
diagram is therefore not answered by either free construction
alone.

Gogi\'c--Toma\v{s}evi\'c \cite[Thms.~1.1--1.2]{J-Idempotent}
give exact idempotent-word results over algebraically closed
fields with characteristic not two, and logarithmic width
bounds for full matrix Jordan algebras over more general
fields. Their rank mechanism relies on successive products
and control of the exceptional/symmetric cases. The compact
real spin and matrix algebras do not simply inherit all such
representability claims, because square-class and positivity
constraints can exclude words. The multiplication semigroup
of spin left multipliers is classified in
\cite[Thm.~1.1]{J-SpinMult}; its invertible part is governed
by a determinant class and its singular ranks by a
quadratic-form condition. Again, arbitrary $L_x$ (where $x$ need
not be positive) is not the probabilistic quadratic compression
$U_{\sqrt a}$.

\section{Products, direct sums, extensions, and local gluing}
Direct sums of finite EJAs have coordinatewise addition,
Jordan multiplication and order, with unit the tuple of units.
Products and coproducts in algebraic categories should not be
confused with the compositional tensor operations of quantum
theory. A direct sum represents a classical selection among
sectors; the tensor product of state spaces seeks independent
joint experiments. The EJA tensor questions are discussed
in the composition chapter.

For a fixed local frame chart, a Jordan embedding into a
specified global EJA requires positivity, product closure,
and a common assignment of shared marked variables.
For spin factors, local Gram coordinate transport is especially
tractable; for matrix charts overlapping algebras, a common
unitary embedding must preserve the entire local Jordan
structure, not just a transition number. The user's
Problem~8 result \cite{H8} gives finite-tree and single-cycle
transport for prescribed complex $C^*$ local charts; it
cannot be promoted to an unrestricted Jordan construction by
taking envelopes. The internal FRT012 result gives a sharper
separator-transport theorem for a particular treewidth-two
configuration of finite local marked operator charts. Its
precise assumptions and scope are developed in the composition
chapter.

Ordinary Jordan algebra extensions can also be obtained by
isotopy, which changes the quadratic product while retaining
a related algebraic structure. For invertible $u$ the isotope
of a unital algebra has a modified product and a modified
unit. Alsaody \cite{J-AlbertRings} studies Albert forms over
rings and related torsors; Thakur \cite{J-Isotopy} studies
Tits-construction invariants under isotopy, and \cite{J-AlbertCyclicity}
shows a cyclic cubic subfield exists after a suitable isotope
of an Albert division algebra over an arbitrary field. This
last result is carefully weaker than a cyclicity claim for
the original algebra. Neither isotope nor algebraic descent
automatically preserves an operational effect order.

Two other extensions of these structures deserve a careful distinction.
The Okubic deformation of Albert geometry \cite[Section 5]{J-Okubic}
uses a nonunital composition product and establishes a coordinate
correspondence with points and idempotents under its deformed charge
and norm. This is not an alternative classification theorem for real
Euclidean Jordan algebras. For positive definite $2$-by-$2$ matrices
the continuous Jordan triple endomorphisms classified in
\cite[Theorems 1 and 3]{J-Molnar} include determinant-based formulas
and reciprocal or adjugate possibilities in the sequential setting.
Their triple-product preservation must not be confused with
linearity and unital Jordan homomorphism of the whole self-adjoint
algebra. The determinant construction in complex Jordan matrix
algebras \cite[Theorem 10.4]{J-Determinants} relies on tripotent
extension and eigenvalues relative to a unit, showing independence
under the allowed change of unit. Its complex Cartan-factor setting
must likewise be kept separate from the determinant of compact real
Albert elements.

\section{Centers, decomposition, gradings, and automorphism geometry}
Define the associative center by the elements whose multiplication
operators commute with the multiplication of every element.
In a simple EJA it consists of scalar multiples of the unit;
in a finite direct sum it is the direct sum of those scalar
centers. Central idempotents therefore give exactly the
decomposition into simple ideals (and sums thereof), and
the central corner compression agrees with projection to
the corresponding factors. In a general Jordan algebra
different definitions of center need to be compared; the
finite formally real setting removes many pathologies.
A single commutative associative subalgebra is not necessarily
central even if it contains a Jordan frame.

Automorphisms preserving the unit act on Jordan frames. For
simple EJA they are transitive on frames; rank and trace are
invariant. On a spin factor, every real-linear orthogonal
transformation of the vector part gives a Jordan
automorphism fixing the scalar part. Conversely a unital
Jordan automorphism preserves the trace and the square norm
on the traceless part, hence restricts to an orthogonal
map. This gives a complete elementary description of the
spin automorphism group. For the Albert algebra, the compact
real automorphism group is $F_4$ with a triality-related
frame stabilizer; the precise distinction between compact
real and split/algebraically closed forms remains important.
Alsaody's frame-scheme results \cite[Props.~3.13--3.14]{J-AlbertRings}
describe the quotient by the corresponding stabilizer over
general rings, subject to fppf and descent hypotheses.

Gradings by groups are structurally richer than central
decompositions, since homogeneous components need not be
ideals. Draper--Mart\'in-Gonz\'alez \cite[Thm.~3]{J-AlbertGradings}
classify eight nontoral inequivalent gradings of the Albert
algebra over algebraically closed fields of characteristic zero,
three of which are fine; the Cartan grading supplies a toral fine
case. C\'ordova-Mart\'inez--Elduque \cite[Thm.~4.1]{J-SemisimpleGradings}
reduce semisimple abelian group gradings to loop algebras of
central simple quotients. These are algebraic results over
specified fields; they do not classify the compact real
geometric phase group of every EJA.

Koshlukov--Yasumura \cite[Thms.~24,25]{J-GradedUJn} classify
group gradings of the Jordan algebra of upper triangular
matrices as elementary or mirror types. Gon\c{c}alves--Salom\~ao
\cite{J-GradedUJ2} derive corresponding explicit graded
polynomial identities in the two-by-two case, distinguishing
finite from infinite fields. Here the radical is essential;
unlike an EJA this algebra need not be semisimple.
One must not interpret these gradings as a decomposition of
quantum sectors. They do show how representation data can
alter an identity theory in a controlled algebraic fashion.

\section{Representation and reconstruction theorems}
The classification of a symmetric cone is one route to an EJA,
not the only reconstruction mechanism. The Koecher--Vinberg
theorem gives a unital EJA structure from a finite-dimensional
homogeneous self-dual cone. The self-duality must be with respect
to a positive definite inner product, not only abstract order
isomorphism with a dual. In the forward direction the positive
quadratic representation acts transitively on the interior:
if $a>0$ then $U_{\sqrt a}(1)=a$, and $U_{\sqrt a}$ is an
order automorphism. Conversely the construction from a symmetric
cone uses its group and an invariant associative inner product.
It is not a general representation theorem for arbitrary
ordered vector spaces.

Barnum--Ududec--van de Wetering \cite{J-BUW} derive self-duality
from homogeneity and pure transitivity, hence the cone arises
from direct sums of isomorphic Jordan factors. Barnum--Hilgert
\cite[Thm.~1.1]{J-StrongSpectral} instead characterize the
finite-dimensional strongly symmetric spectral compact convex
state spaces as simplices or simple EJA state spaces. Their
proof uses the geometry of convex group orbits and polar
representations. Strong symmetry on frames is distinct from
pure-state transitivity, and a theorem about one not
automatically a theorem about the other. Wilce \cite{J-WilceCat}
uses invariant bilinear forms, conjugate states or dagger
structure to supply self-duality, with homogeneity separate.
The approaches may coincide for complex quantum models yet
make genuinely different assumptions.

Niestegge \cite{J-NiesteggeUCP,J-NiesteggeFR,J-NiesteggeInterf}
starts instead from conditional probabilities on sharp events
and no third-order interference. In the order-unit representation
the restrictions on probabilities allow construction of
linear maps on a completed ordered space. Extra Hahn--Jordan,
functional-calculus, positivity of squares and trace symmetry
postulates make the Jordan product possible. This does not
give a Jordan product on every OML. Barnum--M\"uller--Ududec
\cite[Thm.~16]{J-InterferenceSingle} assume projectivity,
symmetry of transition probabilities and purity-preserving
filters for the EJA reconstruction. Their later energy-observability
restriction belongs to a different classification theorem.
The no-higher-interference theorem from purity principles
\cite{J-InterferencePurity} relies on its own operational
postulates. Nakahira \cite{J-Superselection} obtains complex
superselection structures under the specified four operational
postulates, using rank and dimension of composite simple
factors rather than assuming simplicity of every composite.

The Jordan--Hilbert interface is especially precise in the
sequential-product-space theorems of van de Wetering
\cite{J-Jordan,J-Three}. The finite-dimensional SPS class is
not the class of all convex sequential effect algebras (SEAs).
Its spectral, analytic and geometric hypotheses give
homogeneity and self-duality, then the Jordan ordered structure.
The effect-theoretical categorical reconstruction \cite{J-PET}
uses pure maps and independent assumptions on the ambient
category. On a fixed operator or Jordan interval, measurement
dynamics still have to be determined; the phase classification
below exhibits why the ordered carrier may not specify them.

\subsection{Spectrality, JB projections and associative charts}
Jen\v{c}ov\'a--Pulmannov\'a \cite{J-Geometry,J-SpectralOUS,J-SpectralResolution}
compare spectral compression schemes and Jordan-oriented spectral
duality. In the JB case their results identify Rickart
properties with the specified maximal-associative-subalgebra
monotone completeness. Spectral covers, comparable projections
and rational approximations to spectral cuts are the mechanisms
of such theorems. Abstract SEA spectrality requires additional
hypotheses \cite{J-Spectral}, and the presence of finitely many
contexts alone does not give Jordan geometry
\cite{J-Contexts,J-GudderCEA}.

In operator algebra settings one can reconstruct a Jordan
product from much richer projection data. Hamhalter
\cite[Thm.~4.2]{J-HamhalterDye} proves a normal Jordan extension
for complete ortho-morphisms of AW*-projection lattices with
a source lacking type $I_2$ summands. Hamhalter--Turilova
\cite{J-HamhalterTurilova} reconstruct from posets of
associative subalgebras with specified compatibility hypotheses.
Projection maps of a few finite contexts do not carry the
completeness used by these proofs. The algebra can also remain
indistinguishable from its opposite under Jordan maps:
the symmetric product sees neither choice of order in
associative multiplication. Thus Jordan reconstruction alone
is not full associative orientation reconstruction.

\section{Equations, quasi-equations and special-identity witnesses}
For ordinary Jordan algebras the equations are polynomial
identities over a fixed field. A fixed finite-dimensional
Jordan algebra with a multiplication table over a computable
field admits direct verification of a proposed identity by
substitution of independent coordinate indeterminates and
expansion into scalar polynomial coefficients. Over an infinite
field an identity holds exactly when all resulting coefficients
are zero. Thus testing a given polynomial identity on a fixed
explicit EJA with rational (or real algebraic) structure constants
is decidable. This is not an algorithm for the word problem
of arbitrary finitely presented Jordan algebras.

The finitely many simple types of finite-dimensional EJAs
include unbounded matrix sizes and spin dimensions.
Consequently a proof testing one fixed dimension cannot
claim a complete equational theory of all EJAs. The
three-generator map from the free Jordan algebra to the free
special Jordan algebra is a central algebraic distinction.
Glennie \cite[Thm.~2 and Sec.~2]{J-Glennie} proves that its
kernel has no nonzero element of degree below eight and
gives explicit special identities failing in a Cayley matrix
Jordan algebra. The degree statement is for this
\emph{three-generator} kernel, not a blanket minimum in all
signatures. The theorem also distinguishes ordinary identity
laws from speciality of a single algebra: a homomorphic
image of a special algebra need not embed in the same associative
envelope merely because the defining identities pass to it.

One may add real-order predicates, trace, rank, idempotence,
positivity, and guarded orthogonal sums to the language. Formal
reality is not merely the ordinary Jordan identity, since it
requires implications from sums of squares. A finite labeled
projection diagram with the same transition data can satisfy
many of these predicates while violating a polynomial
identity if sufficient multiplication relations are imposed.
This motivates the following rigorous finite-diagram construction.
\subsection{Transition-faithful exceptional diagrams}
The independently checked, unpublished FRT014 report
\cite{FRT014} gives the next explicit calculation. It
distinguishes a minimal number of full contexts, a minimal
number of primitive labels within the exhibited family,
and an upper bound on the global number of elementary
multiplication constraints. All three quantities must not
be conflated. The report uses known Albert mutually unbiased
bases and known four-atom generation criteria as prior
mathematics, with additional explicit coordinate and gate
certificates. We retain its complete proof and its equation
labels for verification.
\subsection{Problem and scope}
FRT-014 requests a finite idempotent diagram in the exceptional Albert algebra, order-reflectingly realizable in a special Jordan algebra when only its projection/order data are retained, but not after additional prescribed Jordan multiplication data are imposed. It also requests a minimum such extension. Before defining a minimum it is essential to distinguish the number of full Boolean contexts, the number of primitive seed labels, and the number of elementary Jordan multiplication constraints. A polynomial evaluation may require many elementary multiplication gates; counting it as one gate would not give an honest lower bound for the latter notion.

We prove an explicit three-full-context theorem whose weak realization preserves the entire pairwise trace table as well as order and orthogonal sums. This answers the transition-faithful three-frame question of the earlier private Jordan/spin survey \cite[earlier registry formulation]{PriorSurvey}, which explicitly left that numerical strengthening open beyond its Proposition 3. We settle the minimum number of contexts, and the minimum number of primitive seeds within the exhibited family. We give an 80-gate special-identity bound and sharpen it to 29 elementary multiplication constraints by a direct Peirce-corner argument when four primitive seeds are used. We do not claim that 29 is a universal minimum of multiplication gates.

Throughout, a finite calculation diagram may include named real linear combinations and specified elementary binary Jordan products of its labels, with the unit, zero and designated inequalities. A realization must respect these equations and inequalities, not just map its initial projections into a Jordan algebra. All products are in the ordinary Jordan algebra language. The distinction between order-reflecting weak projection maps and faithful realizations of these additional equations is the point of the problem.

\subsection{The exact Albert and qutrit diagrams}
Use the Cayley--Dickson convention \(\Oo=\Hh\oplus\Hh\ell\), with
\[
 (a,b)(c,d)=(ac-\bar d b,\ da+b\bar c),\qquad
 \overline{(a,b)}=(\bar a,-b).
 \tag{2.1}
\]
Here \(i,j,ij\) are the usual quaternion units and \(\ell=(0,1)\). Set \(k=j\ell\); this is distinct from \(ij\). The subalgebra \(D=\operatorname{span}_{\R}\{1,j,\ell,k\}\) is an associative quaternion algebra, with \(j k=-\ell\) and all its imaginary coordinates orthogonal to \(i\). The Albert algebra is \(\J=H_3(\Oo)\) with \(x\circ y=(xy+yx)/2\), using ordinary two-factor matrix multiplication, and canonical trace the sum of real diagonal entries. Its rank is three. These are standard Albert and Cayley--Dickson realizations, see \cite{Baez,FK}.

For an octonion column \(v\) whose coordinates lie in a common associative quaternion subalgebra, write \(P(v)=vv^*/\|v\|^2\). Such a nonzero column gives an idempotent of trace one, hence a primitive idempotent of \(\J\). This follows in the associative subalgebra directly from \((vv^*)^2=v(v^*v)v^*\) and carries to \(\J\); no octonion reassociation with three arbitrary factors is used. Let \(e_1,e_2,e_3\) denote the diagonal coordinate idempotents and put \(A=(e_1,e_2,e_3)\).

Define two roots of unity and one unit quaternion:
\[
 \omega_i=-\tfrac12+\tfrac{\sqrt3}{2}i,\qquad
 \omega_k=-\tfrac12+\tfrac{\sqrt3}{2}k,\qquad
 y=\tfrac12(1-j+\ell-k)\in D.
 \tag{2.2}
\]
Then \(|y|^2=1\) and both roots have order three. For \(m=0,1,2\), define
\[
 B_m=P(1,\omega_i^m,\omega_i^{2m}),\qquad
 C_m=P(1,j\omega_k^m,y\omega_k^{2m}).
 \tag{2.3}
\]
In \(B\) all coordinates are in the complex field generated by \(i\); the normalized columns are a unitary Fourier basis. In \(C\), all coordinates are in the associative subalgebra \(D\). Its normalized columns are obtained by the diagonal quaternion unitary \(\operatorname{diag}(1,j,y)\) multiplying the Fourier basis over the complex subfield generated by \(k\). Orthogonality and completeness therefore hold in that associative quaternion algebra: for example
\[
 \tfrac13(1+\overline{\omega_k^m}\omega_k^n+
                    \overline{\omega_k^{2m}}\omega_k^{2n})
       =\delta_{m n}.
\]
The unit row multipliers cancel in this expression and no mixed associators are invoked. Thus \(A,B,C\) are all full Jordan frames of primitive idempotents in \(\J\).

\begin{theorem}[Three Albert MUBs with matching complex MUBs]\label{thm:mub}
For any two different frames among \(A,B,C\), every primitive transition
\(\tr(P\circ Q)\) is exactly \(1/3\). The union of their Boolean projection contexts, retaining inherited order, complements and all defined orthogonal sums, has an injective order-reflecting weak representation in the projection lattice of \(\C^3\), preserving the trace transition value of \emph{every pair} of named projections, not only primitive pairs.
\end{theorem}
\begin{proof}
The coordinate entries of all normalized columns of \(B,C\) have modulus \(1/\sqrt3\), so the two comparisons with \(A\) follow directly from the diagonal entries of the projectors.

For \(B\) versus \(C\), the trace inner product of Hermitian matrices with diagonal entries \(\xi_r,\eta_r\) and upper triangular coordinates \(u_{rs},v_{rs}\) is
\[
 \tr(P\circ Q)=\sum_{r=1}^3 \xi_r\eta_r
       +2\sum_{r<s}\Re(u_{rs}\overline{v_{rs}}).
 \tag{2.4}
\]
This identity uses only two octonion factors at a time. Both projectors have diagonal \(1/3\), so the first sum equals \(1/3\). Write
\(x_m=j\omega_k^m,\ z_m=y\omega_k^{2m}\).
For \(C_m\) the three upper triangular entries are
\((\bar x_m,\bar z_m,x_m\bar z_m)/3\), all in \(D\). Set \(\theta=2\pi m/3\). Using the associative multiplication of \(D\) and \(2\theta\equiv-\theta\pmod{2\pi}\),
\[
\begin{split}
 \Re(x_m)&=0,\\
 \Re(z_m)&=\tfrac12\cos\theta-\tfrac12\sin\theta,\\
 \Re(x_m\bar z_m)&=\Re\big(j\omega_k^{-m}\bar y\big)
               =-\tfrac12\cos\theta+\tfrac12\sin\theta .
\end{split}
\tag{2.5}
\]
For the last equality use \(\Re(j\bar y)=-1/2\), \(jk=-\ell\) and \(\Re(jk\bar y)=-1/2\). Thus the sum of the three real parts is zero for every \(C_m\). The imaginary part of every \(D\)-coordinate is orthogonal to \(i\), hence its real pairing with a \(\C_i\)-coordinate depends only on their real parts. For the \(B_0\) projector, all three upper coordinates are \(1/3\); for either remaining \(B\)-projector all three have real part \(-1/6\). It follows from (2.4)--(2.5) that the second sum is zero for all nine \(B,C\) pairs. This proves the \(1/3\) assertion.

We exhibit the target. In the ordinary qutrit over \(\C_i\), take \(A'\) the coordinate frame, \(B'\) the same complex Fourier frame, and
\[
 C'_m=P(1,\omega_i^m,\omega_i^{2m+1}),\quad m=0,1,2.
 \tag{2.6}
\]
This is a unitary Fourier frame after a diagonal row phase, and both \(A',B'\) and \(A',C'\) are unbiased. For \(B'_n,C'_m\), the overlap amplitude of normalized columns equals
\((1+\omega_i^d+\omega_i^{2d+1})/3\) with \(d=m-n\) modulo three. Its numerator is either \(2+\omega_i\) or \(1+2\omega_i^2\), both of squared modulus 3. Thus their squared overlap is \(1/3\).

The source projection reduct contains \(0,1\), the three primitive idempotents of each frame and their three rank-two complements, hence twenty labels. They are all distinct: within each frame this is clear and different-frame primitives have trace pairing \(1/3\), neither zero nor one. In a rank-three EJA, different primitive idempotents are incomparable, and a primitive is below the complement of another if and only if the two primitives are orthogonal. Distinct rank-two projections are incomparable (rank monotonicity and equality at the same rank), and rank two cannot sit below rank one. Therefore there are no cross-frame orders between nontrivial labels, no cross-frame orthogonal pairs of distinct primitive labels, and no cross-frame orthogonal atom-coatom pair (such a pair would force equality of the complementary primitives). Two coatoms cannot be orthogonal by rank. The three Boolean contexts form an inherited horizontal sum, with no missing order or orthogonal sum. The same argument is valid for the target frame data. Matching labels from each frame gives the claimed order-reflecting map, including all orthogonal sums and complements. Pairwise trace inner products on all signed labels match since complements are \(1-P\) and the ranks and primitive pairings in the two models coincide. Thus the entire \(20\times20\) trace and order tables are identical.
\end{proof}

 \paragraph{A continuous coordinate family.} The same construction and proof apply if \(y\) in (2.2) is replaced by
\[
 y(a,b)=a(1-j)+b(\ell-k),\qquad 2a^2+2b^2=1.
\]
It has unit norm in \(D\). In (2.5) the last two real parts become \(a\cos\theta-b\sin\theta\) and \(-a\cos\theta+b\sin\theta\); hence the whole transition table does not change. This establishes the exact weak-model property for this family, without asserting distinctness of its orbits.

\subsection{Exceptional generation, including minimum context count}
We show that these exactly matching projection data can generate an exceptional Jordan algebra rather than a special one. For distinct ordered indices define the Hermitian off-diagonal entry matrix
\[
 X_{rs}(u)=uE_{rs}+\bar u E_{sr};
 \qquad X_{sr}(u)=X_{rs}(\bar u).
\]
For pairwise distinct \(r,s,t\), direct two-factor matrix multiplication gives
\[
 X_{rs}(u)\circ X_{st}(v)=\tfrac12 X_{rt}(uv). \tag{3.1}
\]
For any Hermitian matrix \(M\), the Peirce extraction
\[
 E_{rs}(M)=4e_r\circ(e_s\circ M)\quad (r\ne s)
 \tag{3.2}
\]
is \(X_{rs}(M_{rs})\); both diagonal and all other off-diagonal entries vanish. The use of \(E_{rs}\) here denotes a linear map, not a matrix unit.

\begin{theorem}[Five seed generation]\label{thm:gen}
The five primitives \(e_1,e_2,B_0,B_1,C_0\) and the unit generate \(\J\). Consequently the three complete frames in (2.3) generate \(\J\). The minimum number of full frames needed to generate a nonspecial Jordan subalgebra is three. Within the particular union of these three frames, five primitive seeds are necessary and sufficient for generating a nonspecial Jordan subalgebra.
\end{theorem}
\begin{proof}
Use \(e_3=1-e_1-e_2\). Let \(u_{rs}=3E_{rs}(B_0)=X_{rs}(1)\) for each of the pairs \(12,13,23\). From \(B_1\) and \(C_0\) we get
\[
 I_{12}=-\frac2{\sqrt3}\left(3E_{12}(B_1)+\tfrac12u_{12}\right)
      =X_{12}(i),\qquad
 J_{12}=-3E_{12}(C_0)=X_{12}(j).
 \tag{3.3}
\]
Use (3.1) with the real entries to move values between Peirce spaces:
\[
 X_{13}(q)=2X_{12}(q)\circ u_{23},\qquad
 X_{23}(q)=2u_{12}\circ X_{13}(q),\qquad
 X_{12}(q)=2 X_{13}(q)\circ u_{23}.
 \tag{3.4}
\]
All three are identities for the stated ordered entries, since the real entry matrix has the same forward or reverse orientation. In particular obtain \(J_{13}=X_{13}(j)\). The third coordinate of \(C_0\) is \(y=(1-j+\ell-k)/2\) before normalization, and its \(13\) entry is \(\bar y/3\). Therefore
\[
 W_{13}=u_{13}+J_{13}-6E_{13}(C_0)=X_{13}(\ell-k),
\]
and transfer it to \(W_{12},W_{23}\) by (3.4). Since \(W_{23}\) has purely imaginary coordinate, \(X_{32}(\ell-k)=-W_{23}\). Applying (3.1) again gives
\[
 -2J_{13}\circ W_{23}=X_{12}(j(\ell-k))=X_{12}(k+\ell).
\]
Thus \(L_{12}=\tfrac12(W_{12}-2J_{13}\circ W_{23})=X_{12}(\ell)\). We now have all three independent units \(i,j,\ell\) in the \(12\)-space. Using (3.4) to transfer them and (3.1) to multiply coordinates on successive edges, with conjugation implemented by reversing an oriented pair, we obtain every element in the following finite basis table:
\[
\begin{array}{c|l}
\text{diagonal}&e_1,e_2,e_3\\
\text{each of }12,13,23&
 X_{rs}(1),X_{rs}(i),X_{rs}(j),X_{rs}(ij),X_{rs}(\ell),
 X_{rs}(i\ell),X_{rs}(j\ell),X_{rs}((ij)\ell).
\end{array}
\tag{3.5}
\]
To spell out the coordinate multiplication operation for any basis inputs \(u,v\), lift \(X_{12}(u)\) to \(X_{13}(u)\) by (3.4) and \(X_{12}(\bar v)\) to \(X_{23}(\bar v)=X_{32}(v)\), then take twice their Jordan product to obtain \(X_{12}(uv)\). The four products \(ij,i\ell,j\ell,(ij)\ell\) give precisely the four remaining basis units. The displayed \(3+3\cdot8=27\) matrices are the standard real basis of \(\J\). This is an explicit generation proof, not a dimension inference from approximate computations.

For the context lower bound, any complete finite frame is contained in the unital Jordan algebra generated by a single element having distinct spectral coefficients on that frame: Lagrange interpolation recovers each idempotent. Thus two full frames generate a Jordan algebra generated by at most two elements and the unit. By the Shirshov--Cohn theorem this algebra is special; see \cite[Thm.~5.1.3]{McC}, so no exceptional Jordan product computation on just those frames can obstruct a special realization. Our three contexts attain the lower bound.

For the final, \emph{family-specific} seed lower bound, any four primitives selected from these three frames contain two from the same frame, hence an orthogonal pair. MacGregor's independently proved primary result \cite[Theorem 5.5(ii)--(iii), proof of part (i)]{J-MacSeq} says such a four-atom family is contained in a quaternionic subalgebra and is special; for three atoms see its Proposition 5.1. Hence four seeds cannot generate the exceptional algebra in this family, whereas the explicit five above do. We do not infer that five are necessary for arbitrary Albert primitives; the four-atom configuration in Section~\ref{sec:four} shows otherwise. For the coordinate family \(y(a,b)\) above, if \(b\ne0\), the \(13\) entry of \(C_0\) contains \(a(1+j)-b(\ell-k)\), which isolates \(\ell-k\) by a linear combination and division by \(b\) in the same proof. If \(b=0\), the full frames still generate \(\J\) by keeping \(C_1\) as well, since \(j\omega_k=-j/2-\sqrt3\,\ell/2\) in its second coordinate yields \(\ell\) directly after the \(12\) Peirce extraction. Thus all parameters produce full exceptional generation.
\end{proof}

\subsection{A standalone special-identity certificate}
Generation by itself only describes the full algebra generated by the seed labels. To obtain a finite \emph{diagram} of multiplication relations that cannot be realized in any special Jordan algebra, we now give an explicit finite calculation with a special polynomial identity. In any Jordan algebra use \(T_x(z)=x\circ z\) and \(Q_x(z)=2x\circ(x\circ z)-x^2\circ z\). Define
\[
\begin{split}
 D(z)&=4(T_xT_y-T_yT_x)z,\\
 U(z)&=4Q_{x\circ y}z-2(Q_xQ_y+Q_yQ_x)z,\\
 D_C(z)&=(D^3+3DU)z,\\
 \psi(x,y,z)&=D_C(z^2)-2z\circ D_C(z).
\end{split}
\tag{4.1}
\]
This is the Shestakov form of the degree-eight Glennie identity (see McCrimmon's account and \cite[Appendix F, preceding Theorem F.6]{J-MacSeq}); the original degree-eight special identity is in \cite{J-Glennie}. We prove its special vanishing directly, avoiding any reliance on a claimed computer-verified equality of polynomial normalizations.

Suppose a special Jordan algebra embeds into \(M^+\) for an associative real algebra \(M\), with product \((ab+ba)/2\). Put \(q=xy-yx\) in \(M\). Expanding (4.1) gives \(D(z)=qz-zq\), \(Q_x(z)=xzx\), and
\[
 U(z)=(xy+yx)z(xy+yx)-2xyzyx-2yxzxy=qzq.
\]
Then
\[
 D_C(z)=D^3(z)+3D(qzq)=q^3z-zq^3.
\]
The last operator is an associative derivation, hence a Jordan derivation; applying it to \(z^2\) gives exactly \(2z\circ D_C(z)\). Thus \(\psi=0\) in \emph{every} special Jordan algebra, irrespective of dimension or field of Hilbert realization.

Now set in our source \(\J\)
\[
 x=e_1-e_3,\qquad y_*=u_{12}+u_{23}-X_{13}(i),\qquad
 z=X_{12}(j)+X_{23}(\ell).
 \tag{4.2}
\]
Here \(y_*\) is unrelated to the unit quaternion \(y\) in (2.2). All entries of \(x,y_*\) lie in \(\C_i\), while the last argument includes independent octonion directions. These matrices are explicit Jordan expressions in the five seeds above. We calculate (4.1) exactly and find
\[
             \psi(x,y_*,z)=24X_{13}((ij)\ell)\ne0. \tag{4.3}
\]
Here is a hand verification of the nonzero \(13\) entry. With \(x,y_*\) as above,
\[
 q=xy_*-y_*x=
 \begin{pmatrix}
 0&1&-2i\\-1&0&1\\-2i&-1&0
 \end{pmatrix},\qquad q^3=-6q-4i\,1.
 \tag{4.4}
\]
The cubic equality follows from \(\tr q=0,\tr q^2=-12,\det q=-4i\), or direct complex matrix multiplication. Whenever two octonion factors lie in \(\C_i\), their associator with any third octonion vanishes, by trilinearity, alternation and \(\C_i=\operatorname{span}(1,i)\). Consequently all mixed matrix reassociations using two matrices in \(M_3(\C_i)\) and one octonionic matrix are valid, including the identities for \(D,U,D_C\) just calculated. They give \(D_C(z)=[q^3,z]\) in \(\J\). The map \(z\mapsto[q,z]=4[T_x,T_{y_*}]z\) is a Jordan derivation (commutators of Jordan multiplication maps are derivations); the \(-6q\) part drops from \(\psi\). Write \(B(z)=[i1,z]\). Its contribution is \(-4(B(z^2)-2z\circ B(z))\). The \(13\) entry of \(z^2\) is \(j\ell\), so by (2.1)
\[
 B(z^2)_{13}=i(j\ell)-(j\ell)i=-2(ij)\ell,\qquad
 (2z\circ B(z))_{13}=2j(i\ell)+2(ij)\ell=4(ij)\ell.
\]
Their difference times \(-4\) is \(24(ij)\ell\). This proves nonvanishing. The companion exact code checks all coordinates of (4.3), including that the other entries vanish except its conjugate \(31\) entry.

To form the finite diagram, retain the three Boolean frames' full signed label set as the projection reduct. Add precisely the intermediate real-linear combinations and elementary multiplication nodes evaluating (3.2)--(3.4) for the entries of (4.2), followed by (4.1), and require the final value to differ from zero. Every faithful realization into a special Jordan algebra would preserve each elementary product and each designated real-linear operation; it would evaluate the last expression to zero by special vanishing, a contradiction. It is \emph{not} necessary to assume that it already preserves the complete multiplication table of \(\J\).

We can additionally ensure that no nonzero idempotent values of intermediate calculation nodes are introduced outside the stated projection reduct. A finite straight-line program may be rescaled node by node while retaining exactly its algebraic force: a linear-combination step \(w_i=\sum_j c_jw_j\) is replaced by \(s_iw_i=\sum_j(c_js_i/s_j)(s_jw_j)\), choosing a positive scalar \(s_i\) having \(\|s_iw_i\|<1\) for nonzero \(w_i\). At a product node \(w_i=w_j\circ w_k\), use the previously scaled operands and choose \(s_i=s_js_k\). If both operands are initial frame idempotents, insert scaled copies (linear nodes, no multiplication cost). In a JB-algebra \(\|u\circ v\|\le\|u\|\|v\|\); hence every nonzero new product subsequently has norm \(<1\). Such a value cannot be an idempotent because every nonzero idempotent has norm one. All scalars are chosen nonzero, so the final inequality survives rescaling. The input labels and their Boolean sum/complement relations remain unscaled. This provides a finite operation-labelled extension whose \emph{full} idempotent calculation reduct is still exactly the weakly and transition-faithfully representable diagram of Theorem~\ref{thm:mub}.

\subsection{Separate four-primitive presentation and gate bound}\label{sec:four}
The general minimum number of arbitrary primitive seeds is four, already implicit in the primary results of \cite[Proposition 5.1 and Theorem 5.5]{J-MacSeq}; we credit that result rather than claiming prior discovery. Here we give a separate explicit weakly \emph{transition-faithful} model and finite multiplication circuit on its known rational four-atom configuration S:
\[
 p_A=P(1,0,0),\quad p_B=P(1,1,0),\quad
 p_C=P(1,i,1),\quad p_D=P(1,j,\ell).
 \tag{5.1}
\]
These are normalized as in Section 2; the input columns each lie in an associative quaternion subalgebra. Direct trace calculation gives \(o_{AB}=1/2\) and each other distinct-primitive transition \(o_{rs}=1/3\), as also obtained in \cite[Appendix F, formula (F.8)]{J-MacSeq}. These nonzero and nonunit transition values imply a horizontal sum of four four-element Boolean contexts on the signed labels.

For an explicit complex qutrit target replace only the last column by
\[
              p'_D=P(1,i,\omega_i).
 \tag{5.2}
\]
The other three columns of (5.1) are unchanged, regarded as complex. The target has \(o'_{AB}=1/2\) and \(o'_{AC}=o'_{AD}=o'_{BC}=o'_{BD}=1/3\) directly. For \(C,D'\) the squared overlap is \(|2+\omega_i|^2/9=1/3\). Thus all six pairwise transitions, and therefore the signed-label order, orthogonal sums and all trace pairings including complements, are matched. The source remains rank-three but exceptional after enforcing the following calculation.

Recover \(e_1=p_A\), \(u_{12}=4(e_1\circ p_B)-2e_1\), \(e_2=2p_B-e_1-u_{12}\), \(e_3=1-e_1-e_2\). Then
\[
\begin{array}{lll}
 u_{13}=3E_{13}(p_C),&u_{23}=2u_{12}\circ u_{13},&
 I_{12}=-3E_{12}(p_C),\\
 J_{12}=-3E_{12}(p_D),&L_{13}=-3E_{13}(p_D),&
 L_{23}=2u_{12}\circ L_{13},\\
 I_{13}=2I_{12}\circ u_{23}.&&
\end{array}
\]
These give exactly the same \(x=e_1-e_3,\ y_*=u_{12}+u_{23}-I_{13},\ z=J_{12}+L_{23}\) as (4.2). Their products then give the nonzero identity failure (4.3), whereas every special algebra has \(\psi=0\). All operations in the circuit are binary Jordan products and real-linear combinations of explicitly named values.

For a precise \emph{upper bound} on elementary multiplication constraints, do not count a full polynomial as one gate. The extraction above takes 12 multiplication gates: one for \(u_{12}\), four two-gate extractions for \(u_{13},I_{12},J_{12},L_{13}\), and one each for \(u_{23},L_{23},I_{13}\). With all \(x,y,z\) formed linearly, in (4.1) precompute \(x^2,y_*^2,x\circ y_*,(x\circ y_*)^2\) (4 gates). For any input \(v\) each \(D(v)\) takes four gates. Each \(Q_t(v)\) with \(t^2\) precomputed takes three gates, so \(U(v)\) takes fifteen (one \(Q_{x\circ y_*}\) and two pairs of nested quadratic maps). Hence \(D_C(v)\) takes \(12+4+15=31\) multiply gates. Evaluate at \(z\) and \(z^2\) (two such calls, and one gate for \(z^2\)); the final \(z\circ D_C(z)\) adds one. Total \(12+4+2(31)+1+1=80\). Linear steps and input scaling are not counted as Jordan multiplications. The exact script separately counts and asserts this upper bound. It is not an optimality claim. By the rescaling construction of Section 4, the product-labelled nodes can be introduced without additional nonzero idempotents in the reduct. The impossibility thus applies to an explicitly specified finite extension, not to every possible absent-product realization of the seed atoms.

\subsection{A smaller, direct 29-product presentation}
The previous certificate uses a universal special identity in unrestricted Jordan variables. A shorter extension of the same four-atom source (5.1) can exploit the marked Peirce relations instead. We give all the additional equations and the direct associative argument, for an arbitrary special Jordan target, not just matrices or positive operators.

\subsubsection{Finite chart relations}
Work initially with the four seed projections (5.1), the unit and their given source order-complement data. The following program recovers a coordinate chart. Labels other than the original seeds may be rescaled by the preceding diagram rule; the notation in this section denotes their unscaled values, thereby specifying exact linear and product equations.

First define linearly after one product \(e_1=p_A,\ u_{12}=4(e_1\circ p_B)-2e_1,\ e_2=2p_B-e_1-u_{12},\ e_3=1-e_1-e_2\). Specify
\[
\begin{gathered}
 e_2\circ e_2=e_2,\quad e_1\circ e_2=0,\quad
 e_1\circ u_{12}=u_{12}/2,\quad e_2\circ u_{12}=u_{12}/2,\quad
 u_{12}\circ u_{12}=e_1+e_2. \tag{6.1}
\end{gathered}
\]
These hold in the actual source (where the labels are the coordinate frame and \(X_{12}(1)\)). Define \(u_{13}=3E_{13}(p_C)\), \(u_{23}=2u_{12}\circ u_{13}\), using exactly the two-product extraction \(E_{rs}\) of (3.2); also specify
\[
                   u_{23}\circ u_{23}=e_2+e_3. \tag{6.2}
\]
In the source \(u_{13}=X_{13}(1),u_{23}=X_{23}(1)\). Finally form
\[
       I_{12}=-3E_{12}(p_C),\quad J_{12}=-3E_{12}(p_D),\quad
       L_{13}=-3E_{13}(p_D),\quad L_{12}=2L_{13}\circ u_{23}.
 \tag{6.3}
\]
Thus \(I_{12},J_{12},L_{12}\) are \(X_{12}(i),X_{12}(j),X_{12}(\ell)\) in the source. These equations comprise 17 specified multiplication constraints including the products defining labels and the extra equalities (6.1)--(6.2); the detailed count is below.

Define on these \(12\)-entries the following fixed bilinear Jordan term with the chart parameters:
\[
                 m(X,Y)=8(X\circ u_{23})\circ(u_{13}\circ Y).
 \tag{6.4}
\]
Specify the four term evaluations constructing
\[
 \mathcal B=m(m(I_{12},J_{12}),L_{12})-
                         m(I_{12},m(J_{12},L_{12})),
 \qquad \mathcal B\ne0.
 \tag{6.5}
\]
Each \(m\) costs three elementary multiplication constraints.

\begin{theorem}[Direct Peirce-chart obstruction]\label{thm:short}
The chart relations (6.1)--(6.5), including their displayed definitions, hold in the Albert source on (5.1), and are inconsistent in every special Jordan algebra. This gives a faithful-special-realization obstruction using at most 29 elementary multiplication constraints on four primitive seeds, with the same transition-faithful weak qutrit reduct as in Section~\ref{sec:four}.
\end{theorem}
\begin{proof}
In the Albert source, (3.1) shows
\[
 2X_{12}(x)\circ u_{23}=X_{13}(x),\quad
 2u_{13}\circ X_{12}(y)=X_{23}(\bar y)=X_{32}(y).
\]
Their twice-product is \(X_{12}(xy)\), so (6.4) is exactly octonion coordinate multiplication on these entries. Consequently
\[
 \mathcal B=X_{12}((ij)\ell-i(j\ell))
            =2X_{12}((ij)\ell)\ne0
\]
by the Cayley--Dickson convention. This checks (6.5) and the other chart equations were just checked.

Now suppose there is a special realization into an associative algebra \(R\) over the reals, with Jordan product \((ab+ba)/2\). We may work in the unital associative corner of the image of the designated Jordan unit: that image \(f\) is idempotent, and \(f\circ X=X\) implies \(X=fXf\) by multiplying the equation \(fX+Xf=2X\) separately on the left and on the right by \(f\): this gives \(fX=Xf=fXf\), and the original equation gives \(X=fXf\). Hence \(f\) acts as the unit throughout; rename it \(1\). For all equations below the symbols now denote their images.

The seed \(e_1=p_A\) is idempotent, and (6.1) supplies idempotency of \(e_2\). Jordan orthogonality \(e_1\circ e_2=0\) implies associative orthogonality: multiply \(e_1e_2+e_2e_1=0\) on both sides by \(e_1\), obtaining \(2e_1e_2e_1=0\), then multiply on one side by \(e_1\) to get \(e_1e_2=e_2e_1=0\). Thus \(e_3=1-e_1-e_2\) is idempotent and orthogonal to both. This argument is purely algebraic in characteristic zero, with no assumed involution or positivity. Every element has a full \(3\times3\) corner decomposition \(X=\sum_{r,s}e_rXe_s\).

For \(r\ne s\), the algebraic expansion of (3.2) is
\[
        4e_r\circ(e_s\circ M)=e_rMe_s+e_sMe_r.
\]
Likewise \(e_r\circ T=e_s\circ T=T/2\) implies \(T=e_rTe_s+e_sTe_r\): multiply the two equations by each \(e_a,e_b\) on the two sides, leaving only the two ordered pairs with exactly one index of each type \(r,s\). Hence (6.1) makes \(u_{12}\) a pure \(12/21\) entry and the extraction makes \(u_{13}\) a pure \(13/31\) entry. Their twice-product is a pure \(23/32\) entry \(u_{23}\). Write
\[
 r_{ab}=e_a u_{\{a,b\}}e_b\quad(a\ne b)
\]
for each upper or lower corner of the respective chart entry. Here \(u_{\{a,b\}}\) is \(u_{12},u_{13}\) or \(u_{23}\) according to the unordered pair. The square equations in (6.1),(6.2), read in each diagonal corner, give
\[
 r_{12}r_{21}=e_1,\quad r_{21}r_{12}=e_2,\quad
 r_{23}r_{32}=e_2,\quad r_{32}r_{23}=e_3 .
 \tag{6.6}
\]
The relation \(u_{23}=2u_{12}\circ u_{13}\) gives
\(r_{23}=r_{21}r_{13}\) and \(r_{32}=r_{31}r_{12}\).
Multiplication by the displayed inverses shows
\[
        r_{13}=r_{12}r_{23},\qquad r_{31}=r_{32}r_{21},
 \quad r_{23}r_{31}=r_{21},\quad r_{13}r_{32}=r_{12}.
 \tag{6.7}
\]
All these formulae remain valid if a corner is zero.

By (6.3) the inputs \(I_{12},J_{12},L_{12}\) lie in the \(12/21\) space, independently of any source-prescribed Jordan multiplication beyond the listed equations: the first two are extractions; \(L_{13}\) is a \(13/31\) entry and its twice-product with the \(23/32\) entry \(u_{23}\) has only \(12/21\) corners. For any two elements \(X=x_{12}+x_{21}\) and \(Y=y_{12}+y_{21}\) of the same space, where \(x_{ab}=e_aXe_b\), etc., the two intermediate factors in (6.4) can be written
\[
\begin{split}
 2X\circ u_{23}&=x_{12}r_{23}+r_{32}x_{21},\\
 2u_{13}\circ Y&=y_{21}r_{13}+r_{31}y_{12}.
\end{split}
\]
Twice their Jordan product and (6.7) give precisely
\[
 m(X,Y)_{12}=x_{12}r_{21}y_{12},\qquad
 m(X,Y)_{21}=y_{21}r_{12}x_{21};
 \tag{6.8}
\]
all other corners vanish. In particular the marked \(12/21\) space is closed under this term. For three inputs the upper corner of either association is
\(x_{12}r_{21}y_{12}r_{21}z_{12}\), and the lower corner of either association is
\(z_{21}r_{12}y_{21}r_{12}x_{21}\). By associative multiplication in \(R\) these are equal, hence \(\mathcal B=0\). This contradicts the single designated nonzero inequality in (6.5). We have derived the contradiction in every special real Jordan algebra, without presupposing that the target is a Hilbert model or that it satisfies any unlisted source relations.

The number of constraints is exact for the specified program as upper bound: 1 for \(u_{12}\); 2 for idempotency and orthogonality of (6.1); 3 for its two Peirce equations and square; 2 for the \(u_{13}\) extraction; 1 for \(u_{23}\) and 1 for (6.2); 6 for the three extractions in (6.3) and 1 for \(L_{12}\), total 17. Four evaluations of (6.4) add \(4\cdot3=12\), total 29. We count every imposed elementary Jordan multiplication, including square and zero-product equations, but not a real linear combination or equality of already defined labels. In the source all extra calculation labels can be rescaled as in Section 4 to be nonidempotent unless zero, by replacing each recorded product \(w_i=w_j\circ w_k\) with \((s_jw_j)\circ(s_kw_k)=(s_js_k/s_i)(s_iw_i)\). The right side is a linear expression in an existing label; to avoid adding a new idempotent label scale both operands to norm \(<1\) whenever necessary. This also covers constraints such as the square equations whose output is itself a linear combination of already named variables. Thus no extra Jordan multiplication is consumed by this normalization, and no new nonzero idempotent label changes the weak reduct. The bound concerns the stated representation language and is not a lower bound or proof of optimality.
\end{proof}

\subsubsection{Exact gate list}
For reproducibility, the following lists every counted product equation, in its
unscaled notation. The linear definitions of \(e_2,e_3\) after gate 1 are as above;
the extraction intermediates \(a,b,c,d\) are disposable product labels.
\[
\begin{array}{rll@{\qquad}rll}
\toprule
\text{No.}&\text{Product}&\text{Value}&\text{No.}&\text{Product}&\text{Value}\\
\midrule
1&e_1\circ p_B&(u_{12}+2e_1)/4&
10&e_2\circ p_C& b\\
2&e_2\circ e_2&e_2&
11&e_1\circ b&-I_{12}/12\\
3&e_1\circ e_2&0&
12&e_2\circ p_D& c\\
4&e_1\circ u_{12}&u_{12}/2&
13&e_1\circ c&-J_{12}/12\\
5&e_2\circ u_{12}&u_{12}/2&
14&e_3\circ p_D& d\\
6&u_{12}\circ u_{12}&e_1+e_2&
15&e_1\circ d&-L_{13}/12\\
7&e_3\circ p_C&a&
16&L_{13}\circ u_{23}&L_{12}/2\\
8&e_1\circ a&u_{13}/12&
17&u_{23}\circ u_{23}&e_2+e_3\\
9&u_{12}\circ u_{13}&u_{23}/2&&&\\
\bottomrule
\end{array}
\]
For each indexed row below, its three gate numbers (in order) impose
\(X\circ u_{23}=A_k\), \(u_{13}\circ Y=B_k\) and
\(A_k\circ B_k=M_k/8\), with the indicated \(X,Y\).
\[
\begin{array}{ccll}
\toprule
 k&\text{Gate numbers}& X&Y\\\midrule
1&18,19,20&I_{12}&J_{12}\\
2&21,22,23&J_{12}&L_{12}\\
3&24,25,26&M_1&L_{12}\\
4&27,28,29&I_{12}&M_2\\
\bottomrule
\end{array}
\]
The final designated nonzero relation is \(M_3-M_4\ne0\).
In every special realization (6.8) implies \(M_3=M_4\) by associative
corner composition. In the specified source their difference equals
\(2X_{12}((ij)\ell)\). The gate list imposes no further nonlisted
product relations; its order may differ from the exact script's evaluation
order since all operands are available when used.

\subsection{Reproducibility and research-status boundary}
The companion \texttt{check\_albert\_frames\_v02.py} uses exact rational algebraic-number arithmetic in \(\mathbb Q(\sqrt3)\), with the Cayley--Dickson product (2.1) generated on all 64 ordered pairs of basis octonions. It checks:
\begin{enumerate}
\item all source and target rank-one projections are Hermitian, idempotent and of trace one; all frame orthogonalities and sums are exact;
\item all 27 cross-primitive transitions of each model equal \(1/3\);
\item the complete \(20\times20=400\) comparisons of signed projection order, orthogonality, orthogonal sum labels, and traces agree (order tested via \(P\circ Q=P\));
\item all 27 basis entries in (3.5) are generated explicitly using Peirce extraction and transfer, including by the five seeds;
\item \(\psi(x,y_*,z)\) has exactly nonzero entries \(13=24(ij)\ell,\ 31=-24(ij)\ell\);
\item the four-atom source/target match the six transition probabilities and the four-seed special-identity calculation uses exactly 80 specified multiplication gates; the direct Peirce chart tests all stated equations and has 17 setup plus 12 associator multiplication constraints, totaling 29, with the exact nonzero output in the preceding Peirce-corner calculation.
\end{enumerate}
All equalities are exact; no numerical optimization or generic-position assertion is used.

The new three-frame construction resolves the transition-faithful exceptional diagram question posed in the earlier survey \cite[earlier survey comparison]{PriorSurvey}. Its Proposition 3 already provided a three-frame order-faithful existence proof by a generic perturbation and a Glennie identity, but it explicitly lacked the numerical transition matching. Here all frames and their common complex target are given by exact algebraic coordinates, all transition values agree, and a special polynomial is evaluated explicitly. The minimum three-context result is a consequence of the known two-generator speciality theorem (also covered by the more general two-associative-subalgebra theorem of \cite{J-ShirshovJB}), and the unrestricted minimum four primitive seeds was already established in the work \cite{J-MacSeq}. The latter's configuration (5.1) is credited as known, not relabelled as a newly discovered exceptional configuration; we supply explicit transition-matched qutrit data and two counted finite Jordan operation circuits on it, one using the universal special identity and the shorter one using directly proved associative-corner constraints. The five-seed minimum applies only within our three-frame union. Albert MUB existence itself is known: Cohn--Kumar--Minton \cite[Theorem 8.3, formula (8.2)]{J-CKM} constructed a 39-point code of thirteen mutually unbiased frames. In fact it includes the coordinate frame, the complex Fourier frame, and the second-type columns \((1,\omega_i^m j,\omega_i^{-m}\ell)/\sqrt3\). The last includes \(P(1,j,\ell)\), and with the first two frames the same Peirce extraction immediately yields \(i,j,\ell\) and generates the Albert algebra. Hence the mere existence of an exceptional-generating MUB triple also follows from that known code plus this generation observation; we do not assert first priority for existence of such a triple. Our displayed independent coordinate family has its whole \(C\) frame in one fixed associative quaternion algebra \(D\) and supplies the explicit matching qutrit, finite calculation and exact context/seed statements. MacGregor \cite{J-MacCode} studies the thirteen-frame tight code further. In addition \cite[Proposition 8.10]{J-MacSeq} gives the Markov-chain formula for sequences of \emph{complete} primitive frame measurements: from the maximally mixed state their probabilities depend only on the transition matrices. Thus our exactly matched frames also give the same complete-measurement statistics as the qutrit model in that regime, a direct application of that earlier proposition, not a claim about all two-outcome or arbitrary coarse measurements. Broader published priority for this particular explicit construction and proof circuit remains uncertified.
A separate, stronger operational discrimination result of MacGregor
\cite[Theorem 6.1 and Proposition 6.2]{J-MacSeq} concerns binary
ideal-measurement words, not elementary Jordan multiplication
constraints. For every generating quadruple of Albert atoms,
from the maximally mixed state $e/3$ no sequential projective
model of arbitrary dimension and arbitrary projection ranks over
$\R,\C,\Hh$, with any state, reproduces all words of length at most
seven beginning with yes on $A$. Starting from $p_A$ gives the
corresponding six-step exclusion. Conversely the proposition gives
a mixture of two quaternionic quadruples, realized by block diagonal
complex projections on $\C^{12}$, reproducing from $e/3$ every word
of length at most six. Thus the operational separating length
$L_{\min}=7$ in the stated model class is distinct from the
29-elementary-product upper bound above: neither metric can be
substituted for the other.

The registry also lists Higuchi's R2 (\href{https://doi.org/10.5281/zenodo.25406043}{Zenodo 25406043}), R10 (\href{https://doi.org/10.5281/zenodo.25566167}{Zenodo 25566167}), and R19 (\href{https://doi.org/10.5281/zenodo.25548068}{Zenodo 25548068}). The R10 primary source was checked: its pointed-witness gluing theorem matches all shared projection word states, not merely pairwise transition traces, for Hilbert lattice evaluations. R19 concerns nonfinite axiomatization of Hilbert lattice identities and was previously checked in full for FRT-001. R2 is listed as a critical height-three lattice/identity resource; its primary text was not recovered in this pass. None is imported as a claim about Albert speciality. The closest direct prior in the earlier private survey is the three-frame and special-identity analysis in \cite{PriorSurvey}.

\subsection{A one-additional-product obstruction in the expanded linear language}
The later independently checked private FRT014 v0.3 supplement
\cite{FRT014one} proves a sharp count in a different optimization
regime. The base is a finite weak order-reflecting projection diagram
\emph{together with} all specified real-linear dependencies of marked
values. The base must admit a special realization simultaneously
preserving those dependencies. Arbitrarily many projection labels
are allowed and their inherent idempotency is not charged as an
additional product. In that precise language one counts only
additional explicit binary products $P\circ Q=R$ with marked values
or prescribed linear combinations. The least positive count is one.

Here is the mechanism. Write $E_{ij}=e_i+e_j$ for coordinate
idempotents and $X_{ij}(u)$ for the off-diagonal Hermitian edge
with upper octonion entry $u$ and lower entry $\bar u$. Set
$\mathcal U=\{1,i,j,\ell,k,m,n\}$, where $k=ij$, $m=j\ell$,
$n=k\ell$ and $im=-n$. Include the coordinate marks and the four
balanced/tilted primitive marks for each edge and each $u$,
\[
 p_{ij}(u)=\tfrac12(E_{ij}+X_{ij}(u)),\qquad
 s_{ij}(u)=\tfrac12(E_{ij}+(e_i-e_j+X_{ij}(u))/\sqrt2),
\]
and their relative complements. Include sixteen three-corner
marks $\mathcal R(a,c,b)=(1+X_{12}(a)+X_{23}(c)+X_{13}(b))/3$
for $b=ac$, namely the unit triple, the two transport triples
for each nonunit symbol, and $(i,j,k),(j,\ell,m),(k,\ell,n)$.
They are primitive idempotents by alternativity. Add their global
complements and bounds: 103 primitive labels, 208 total marks,
43 complete orthogonal frames. Preserve all inherited orders
and the marked orthogonal sums.

The weak and linear base has a faithful special realization in
$\bigoplus_{t=1}^{7}H_3(\C)$: replace each $u$ at every edge
by $\zeta^{t h(u)}$, where
$\zeta=(100+\mathrm i)/(100-\mathrm i)$ and the exponents of
$(1,i,j,\ell,k,m,n)$ are $(0,1,2,4,3,6,7)$.
The transport and triangular product relations are satisfied
multiplicatively by these phases. Their distinct arguments
in an arc shorter than $\pi/2$ preserve exactly the designated
equalities, antipodal pairs and orthogonality relations of the
projection labels, as verified by the trace equations in the
supplement. The seven distinct phase nodes give an invertible
Vandermonde matrix, so the map is also linearly injective on the
24-dimensional marked span. It is not a positive order embedding
on that real span. In particular it need not preserve numerical
transition probabilities.

In any competing special realization of the base, work in an
associative envelope. The balanced and tilted idempotent equations
force $X_{ij}(u)$ to have zero diagonal corners and invertible
off-diagonal entries, with opposite edge entries their corner
inverses. If $U_{ij}(u)=e_iX_{ij}(u)e_j$, the $(1,3)$ entry
of $\mathcal R(a,c,b)^2=\mathcal R(a,c,b)$ yields
$U_{12}(a)U_{23}(c)=U_{13}(b)$. The unit transports identify
all these edge labels with invertible elements $T(u)$ of the
nonzero associative $e_1$ corner. The three triangle equations
then force
\[
 T(i)T(j)=T(k),\quad T(j)T(\ell)=T(m),\quad T(k)T(\ell)=T(n),
 \qquad T(i)T(m)=T(n).
\]
There is no contradiction so far. But impose just one additional
product of marked primitives $P=p_{12}(i),Q=p_{23}(m)$:
\[
 P\circ Q=\tfrac18(2e_2+X_{12}(i)+X_{23}(m)-X_{13}(n)).
\]
The output is a specified linear combination of already marked
values, not necessarily a primitive. It holds in the Albert
source by $im=-n$, whereas in any special envelope the same
corner expansion forces $T(i)T(m)=-T(n)$. This contradicts
invertibility over the reals. Since the base has a faithful
special model before imposing the product, zero additional
products do not obstruct it. The count one is thus sharp in
this stipulated weak-plus-linear language. The full source
calculation, all marked orthogonality comparisons and exact
verification script are supplied in the separate proof companion.

The earlier four-seed 29-product calculation remains a valid
upper bound for its own transition-faithful diagram, and
MacGregor's $L_{\min}=7$ is a different operational length.
The larger one-product diagram exchanges many free projection
labels and specified linear dependencies for fewer charged
explicit products. It is not an improvement of the fixed
transition-faithful diagram's minimum, and does not show the
original order/complement/sum-only diagram alone forces a
one-product obstruction. Neither the minimum of additional
constraints in that stricter original language nor the minimum
number of original labels has been determined. Priority of
this particular one-gate construction is unestablished.

Registry FRT-014 remains \textbf{PARTIAL} relative to its
original unrestricted diagram-only formulation: the
transition-matched existence and minimum context count,
the stated seed bounds and the 29-product bound are proved,
and the one-product minimum is sharp only under the
explicit linear-dependency convention stated above.

\subsection{Positive-special obstruction with no separate base linear constraints}
The separately checked supplement \cite{FRT014positive}, whose proof is reproduced in this subsection, addresses the following further question. The registry FRT-014 asks for the smallest enlargement of a finite weak diagram of Albert idempotents (only their complements, defined orders and orthogonal sums) which becomes impossible in a special Jordan realization after designated Jordan products are retained. The previous v0.3 supplement \cite{FRT014one} established one additional product in a language allowing independent linear relations, even for arbitrary algebraic special targets. Here the base has strictly projection relations only; real-linear expressions occur only in the single new displayed equation. The target is the projection set of a nonzero unital complex $C^*$-algebra, or a real or quaternionic Hilbert operator model via its standard faithful real-linear complex realization. We say that a positive-special realization is normalized if the marked unit is the target unit and the marked zero is zero. A joint realization must preserve the specified relations. Order reflection is required of our weak witness, but impossibility below rules out even normalized order-preserving realizations with the added equation.

We do not silently assume linearity of a weak realization, continuity, or preservation of unmarked products. The target restriction permits positive vector states, which will force local linearity from all projection relations of three local algebras. Finiteness is then proved by the universal projection algebra, not by truncating the Gleason argument at an unproved finite stopping depth.

\subsubsection{A large weak diagram in three quaternionic charts}
Write $\J=H_3(\Oo)$ for the real Euclidean Albert algebra with product $a\circ b=(ab+ba)/2$. Use Cayley--Dickson multiplication
\[
 (a,b)(c,d)=(ac-\bar d b,\,da+b\bar c)
 \qquad(a,b,c,d\in\Hh).
\]
Let $i,j$ be the standard quaternion units, $k=ij$, $\ell=(0,1)$, $m=j\ell$, $n=k\ell$. The eight usual octonion basis units include $1,i,j,k,\ell,m,n$; they are real orthonormal. The three spaces
\[
 K_1=\langle1,i,j,k\rangle_{\mathbb R},\quad
 K_2=\langle1,j,\ell,m\rangle_{\mathbb R},\quad
 K_3=\langle1,k,\ell,n\rangle_{\mathbb R}
\]
are associative quaternion subalgebras. For example the two imaginary generators square to $-1$ and anticommute, and their product is the indicated fourth basis unit. These assertions follow by direct Cayley--Dickson multiplication; the three tables are also checked by the accompanying exact script. We put $J_a=H_3(K_a)$ for $a=1,2,3$, ordinary quaternionic Hermitian Jordan subalgebras of $\J$. Their pairwise intersections are exactly the Hermitian matrices over the corresponding common complex planes $\langle1,j\rangle$, $\langle1,k\rangle$, $\langle1,\ell\rangle$.

Let $D_\infty$ have as marks the union of the projection sets of $J_1,J_2,J_3$, identified whenever they are the same Albert element. Give these marks all inherited orders and orthogonal sums whose outputs are marked, all complements, and both bounds. This is a marked diagram, not a new assertion that its union is an orthomodular lattice. Each full local projection lattice is included, together with all its relations. We impose no other real-linear equations on the marks.

\paragraph{A faithful finite-dimensional positive-special realization.}
Let $X,Y,Z$ be the usual Pauli matrices and write $I_2$ for the two-dimensional identity. Distinguish the scalar imaginary unit $\mathrm i$ from the quaternion symbol $i$. Put
\[
 I=\mathrm i Z\otimes I_2,\qquad
 J=\mathrm i X\otimes I_2,\qquad
 L=\mathrm i Z\otimes Z.
\]
These are skew-adjoint unitaries, each of square $-I_4$. Set
\[
 K=IJ=-\mathrm iY\otimes I_2,\quad
 M=JL=\mathrm iY\otimes Z,\quad
 N=KL=\mathrm iX\otimes Z.
\]
The pairs $(I,J),(J,L),(K,L)$ anticommute and satisfy the quaternion relations. Hence substitution
\[
 (1,i,j,k,\ell,m,n)\longmapsto (I_4,I,J,K,L,M,N)
\]
is a unital real $*$-homomorphism on each $K_a$ and agrees on all intersections. Its values are mutually orthonormal for the normalized real Hilbert--Schmidt form $\tfrac14\operatorname{Re}\tr(UV^*)$, as follows from the distinct Pauli tensors. Notice that in the associative model $IM=N$, whereas in the source
\begin{equation}\label{v04:eq:sign}
 im=(i,0)(0,j)=(0,ji)=-n .
\end{equation}
For all entries in $K_1+K_2+K_3$ extend the substitution real-linearly. Applying it entrywise to the real span of $J_1+J_2+J_3$ defines a real-linear map $\Phi$ into $H_3(M_4(\C))=H_{12}(\C)$; it preserves the unit and is a Jordan homomorphism on each individual $J_a$. Consequently every element of $D_\infty$ maps to an orthogonal projection.

For Hermitian matrices in the source span, the Albert trace form is
\[
 \tr(A\circ B)=\sum_r A_{rr}B_{rr}
       +2\sum_{r<s}\operatorname{Re}(A_{rs}\bar B_{rs}).
\]
Entrywise orthonormality shows
\begin{equation}\label{v04:eq:trace}
 \tfrac14\tr\bigl(\Phi(A)\circ\Phi(B)\bigr)=\tr(A\circ B).
\end{equation}
For any projection idempotents $P,Q$ of a Euclidean Jordan algebra with its trace form, $P\circ Q=0$ iff $\tr(P\circ Q)=0$. Indeed $\tr(P\circ Q)=\langle L_P Q,Q\rangle$ because $Q^2=Q$ and the trace form is associative. The Peirce eigenvalues of the self-adjoint $L_P$ are $0,1/2,1$, so this quantity vanishes iff $L_P Q=0$. Also $P\le Q$ iff $P\circ(1-Q)=0$ (the Peirce-1 condition). Apply these facts and \eqref{v04:eq:trace} to all marked pairs and their complements. The map reflects every marked order and equality, preserves every orthogonality, and by linearity realizes all marked sums and complements. Thus the entire weak diagram, not just selected local charts, has a normalized, order-reflecting positive-special realization in complex dimension 12.

\subsubsection{Weak relations force local linearity in every positive-special model}
\begin{lemma}\label{v04:lem:G}
Let $f$ send the projections of $H_3(\Hh)$ into the orthogonal projections of $B(\mathcal H)$, where $\mathcal H\ne0$ is a complex Hilbert space, preserving bounds, complements and every orthogonal sum. Then $f$ extends uniquely to a unital real-linear Jordan homomorphism on $H_3(\Hh)$.
\end{lemma}
\begin{proof}
For every unit vector $\xi\in\mathcal H$, $P\mapsto \langle f(P)\xi,\xi\rangle$ is a nonnegative normalized, finitely additive probability measure on the entire quaternionic projection lattice of dimension 3. Countable orthogonal families there contain at most three nonzero members, so it is also countably additive. Moretti--Oppio's corrected quaternionic Gleason theorem \cite[Theorem~3.3(a)]{J-MorettiOppio} gives a positive quaternionic density $T_\xi$ such that the measure equals the real trace pairing with $T_\xi$. In particular it is the restriction of a real-linear functional on the entire quaternionic Hermitian algebra.

Choose a real-linear basis $P_1,\ldots,P_s$ of the source consisting of projections; such a basis exists because every Hermitian element is a finite real-linear combination of its spectral projections. Define $F(\sum_t c_tP_t)=\sum_t c_t f(P_t)$ for real $c_t$. For any projection $P$, the vector state of $f(P)-F(P)$ is zero on every unit vector, by the just established real-linear extension of that state's measure. This difference is self-adjoint, so vector state separation gives $f(P)=F(P)$. Thus $F$ is the unique real-linear extension. If a Hermitian $A$ has spectral decomposition $A=\sum_u\lambda_uQ_u$, then $F(A)=\sum_u\lambda_u f(Q_u)$ and the images of the $Q_u$ are orthogonal projections; hence $F(A)^2=\sum_u\lambda_u^2 f(Q_u)=F(A^2)$. Polarization proves preservation of the Jordan product.
\end{proof}

Now let a normalized positive-special realization of $D_\infty$ be given. By a faithful complex Hilbert representation of its unital $C^*$-target we can regard it as a map into $B(\mathcal H)$. The real or quaternionic operator cases reduce likewise by realification and complexification. Apply Lemma~\ref{v04:lem:G} to each $J_a$. The local extensions agree real-linearly on $J_a\cap J_b$ since this intersection is itself a Hermitian Jordan algebra spanned by its projections, all of which are shared marks. In particular every real-linear formula involving elements of a single chart below follows from the weak relations and is not separately imposed.

\subsubsection{The forced associative transport and the single equation}
In the source let $e_r$ be the three coordinate projections, $E_{rs}=e_r+e_s$, and $X_{rs}(u)$ be the source Hermitian matrix with entries $u$ and $\bar u$ on the $rs$ and $sr$ slots, respectively, for $r<s$, all other entries zero. For every $u\in\mathcal U=\{1,i,j,k,\ell,m,n\}$ the projection
\[
 p_{rs}(u)=\tfrac12(E_{rs}+X_{rs}(u))
\]
is in a local chart. Use the same symbols for the marked images of projections and write $X_{rs}(u)=2p_{rs}(u)-E_{rs}$ in the target. In every relevant local Jordan homomorphism these expressions are the actual images of the indicated source elements. The orthogonal $e_r$ sum to 1. In each chart containing $u$ the source equations $X_{rs}(u)^2=E_{rs}$, $e_r\circ X_{rs}(u)=e_s\circ X_{rs}(u)=X_{rs}(u)/2$, and $e_t\circ X_{rs}(u)=0$ for $t\notin\{r,s\}$ hold. Thus in the associative target these matrices have pure off-diagonal Peirce support and square $E_{rs}$. Explicitly left and right multiplication by the three $e_t$ in the half-action equations give the support. Put $U_{rs}(u)=e_rX_{rs}(u)e_s$. The reverse corner $e_sX_{rs}(u)e_r$ is its two-sided rectangular inverse, with products $e_r,e_s$ respectively. These identities for $u=1$ force every coordinate projection nonzero in the normalized nonzero target.

For unit octonions $a,c$ and $b=ac$ within one of the three quaternionic charts, the rank-one idempotent
\[
 R(a,c,b)=\tfrac13\left(1+X_{12}(a)+X_{23}(c)+X_{13}(b)\right)
\]
belongs to that chart: using $(ac)\bar c=a$ and $\bar a(ac)=c$, its square equals itself and its trace is one. Its target image has the same linear expression by Lemma~\ref{v04:lem:G}. Its $(1,3)$ associative corner equation in $R^2=R$ gives
\begin{equation}\label{v04:eq:triangles}
 U_{12}(a)U_{23}(c)=U_{13}(b).
\end{equation}
We use the triples $(1,1,1)$, $(u,1,u),(1,u,u)$ for $u\in\mathcal U\setminus\{1\}$, and $(i,j,k),(j,\ell,m),(k,\ell,n)$. Each indicated triple lies entirely in at least one local chart. Put $F=U_{12}(1), G=U_{23}(1)$ with their rectangular inverses, and $T(u)=U_{12}(u)F^{-1}$ in the nonzero associative corner $e_1B(\mathcal H)e_1$. The unit triples in \eqref{v04:eq:triangles} imply
\[
 U_{12}(u)=T(u)F,\quad U_{13}(u)=T(u)FG,\quad
 U_{23}(u)=F^{-1}T(u)FG.
\]
Substituting into the other three instances gives
\[
 T(i)T(j)=T(k),\quad T(j)T(\ell)=T(m),\quad T(k)T(\ell)=T(n).
\]
Associativity therefore forces $T(i)T(m)=T(n)$. All $T(u)$ are invertible in that nonzero corner. No cross-chart product has yet been imposed.

Choose the raw marked primitives $P=p_{12}(i)$ and $Q=p_{23}(m)$. The source equation
\begin{equation}\label{v04:eq:gate}
 \boxed{\quad 8(P\circ Q)=\underbrace{2e_2+X_{12}(i)+X_{23}(m)-X_{13}(n)}_{\text{a specified real-linear expression in marks}}.\quad}
\end{equation}
is valid in the Albert algebra: expand the balanced projections and use $2X_{12}(i)\circ X_{23}(m)=X_{13}(im)=-X_{13}(n)$ by \eqref{v04:eq:sign}. This is one extra binary Jordan product, not a long polynomial declared to be one product. The right side uses only the indicated linear expression $X_{rs}(u)=2p_{rs}(u)-E_{rs}$. In a normalized positive-special realization of the entire weak $D_\infty$, taking the $(1,3)$ corner of \eqref{v04:eq:gate} gives $U_{12}(i)U_{23}(m)=-U_{13}(n)$; in transported coordinates this says $T(i)T(m)=-T(n)$. It contradicts the forced positive sign. We have ruled out even a nonfaithful normalized realization of the weak relations plus that one equation.

\subsubsection{Finite extraction without separately added linear equations}
\begin{theorem}\label{v04:thm:finite}
There is a finite marked diagram $D$ of actual Albert projection idempotents, imposing only their inherited marked orders, orthogonal sums, complements and bounds, with a simultaneous order-reflecting realization in $H_{12}(\C)$, such that adding the single equation \eqref{v04:eq:gate} makes a normalized realization by projections in any nonzero unital complex $C^*$-algebra impossible. If one counts only additional elementary Jordan product equations and permits linear expressions in their specified output, the minimum additional count in this positive-special category is one. The theorem does not provide a numerical bound on the number of projection labels.
\end{theorem}
\begin{proof}
Take the universal unital complex $C^*$-algebra $A_0$ freely generated by one projection for every label of the set $D_\infty$ (the full unital free product of copies of $\C^2$). For each prescribed weak relation use its ordinary bounded projection $*$-polynomial defect: bounds are the zero and unit defects, complements have $p+p'-1=0$, orders have $pq-p=0$, and named orthogonal sums have $p+q-r=0$ and $pq=0$. For projections these are precisely the corresponding positive-special relations, and taking adjoints yields the reverse ordered products if needed. Add to the defects the single polynomial \eqref{v04:eq:gate}, interpreted using $A_0$'s symmetrized product of the two marked primitive inputs. Let $I$ be the closed two-sided $*$-ideal generated by all defects.

If $A_0/I\ne0$, it is a nonzero unital $C^*$-algebra and has a faithful unital Hilbert space representation. Its projection generators would give a normalized realization of the whole weak diagram plus \eqref{v04:eq:gate}, which was just ruled out. Hence $1\in I$. Finite linear sums of elements $afb$, where $f$ ranges over individual defects and their adjoints and $a,b\in A_0$, form a dense algebraic two-sided ideal in $I$. Select such a finite sum $h$ with $\|1-h\|<1$. This $h$ is invertible by the norm-convergent geometric series for $1-h$. Thus already the closed ideal generated by the finitely many defects used in $h$ contains $1$. Add the single gate to this finite set if needed.

Take $D$ to consist of all marked labels appearing in that finite subcollection, the gate labels, bounds and their complements. This is a finite set of actual Albert idempotents. Give it all the inherited weak relations among its marks. Every finite weak realization into a nonzero unital $C^*$-algebra with the gate extends to an assignment of projections for every unused free generator of $A_0$ by arbitrary values (for instance zero); no unused relation is required of that assignment. By the free universal property it induces a unital $*$-homomorphism annihilating the finitely many selected defects. That would annihilate their full ideal, hence 1, a contradiction. This proves finite impossibility, without an assumption that finitely many Gleason equations already suffice for linearity.

On the other hand, restricting $\Phi$ of the three-chart construction above preserves and reflects the whole finite weak datum $D$, even if extra inherited relations have now been included. Thus the zero-gate base is feasible and the one-gate extension is not. Zero cannot witness a first obstruction in this count, establishing minimality one.
\end{proof}

\subsubsection{Two precise changes of language}
\paragraph{A zero-output equation with nonprojection operands.}
For clarity, a single zero-output equation is also possible if linear expressions in the two operands are permitted. Put
\[
 A=X_{12}(i)+X_{13}(n),\qquad B=X_{23}(m)+e_1 .
\]
Then $2A\circ B=0$ in the source: the $(1,3)$ and $(1,2)$ contributions are respectively $X_{13}(im+n)=0$ and $X_{12}(n\bar m+i)=0$, with $n\bar m=-i$ by the octonion inverse property and \eqref{v04:eq:sign}. All other entries vanish. In the forced associative transport of the associative transport calculation above one instead has $U_{12}(i)U_{23}(m)=U_{13}(n)$ and $U_{13}(n)U_{23}(m)^{-1}=U_{12}(i)$; their adjoint reverse entries satisfy the analogous equations. Expanding gives $2A\circ B=2X_{12}(i)+2X_{13}(n)\ne0$. Compactness as in Theorem~\ref{v04:thm:finite} yields another finite weak diagram with that one zero-output equation. Neither operand of this alternative is asserted to be an original idempotent; it is not used to prove a raw-projection-only minimum.

\paragraph{Projection-valued product equations are different.}
\begin{proposition}
For the particular $D_\infty$ of the three-chart construction above, the weak witness $\Phi$ respects \emph{every} true equation $P\circ Q=R$ whose three labels are marked idempotents, including $R=0$. In fact it respects them simultaneously.
\end{proposition}
\begin{proof}
By the associative trace form and $P\circ(1-P)=0$,
$\tr(R\circ(1-P))=\langle P\circ Q,1-P\rangle=\langle Q,P\circ(1-P)\rangle=0$. The same holds for $Q$ in place of $P$. The projection trace criterion in the three-chart construction above implies $R\le P,Q$. For the target orthogonal projections $r=\Phi(R)$, $p=\Phi(P)$, $q=\Phi(Q)$ we therefore have $r\le p,q$. Their positive normalized trace satisfies $\tfrac14\tr((p-r)\circ(q-r))=\tr(P\circ Q)-\tr(R)=0$ by \eqref{v04:eq:trace}. The two differences are orthogonal projections with zero trace product, hence orthogonal. Thus $pq=qp=r$ and $p\circ q=r$ as asserted.
\end{proof}
The gate \eqref{v04:eq:gate} specifically has a non-idempotent, linear-combination output: it cannot be replaced in this construction by an equation named only on old projection labels. If a fresh non-idempotent output label is left wholly unconstrained apart from being the value of the one product, it can always be assigned that value in any weak witness, and does not by itself force failure. This supplement therefore does not settle the original strict raw-idempotent-only enlargement problem if it permits neither linear expressions in product constraints nor auxiliary product relations.

\subsubsection{Conclusion and remaining obligations}
The previous finite explicit one-product obstruction \cite{FRT014one} (v0.3) applies to arbitrary algebraic special targets but imposed separate linear relations. Theorem~\ref{v04:thm:finite} removes those relations and uses only finite inherited weak projection data plus one product with a specified linear output, for positive-special targets. Its new mechanism is the local Gleason extension and finite extraction by the universal projection $C^*$-algebra. Quaternionic Gleason and the universal $C^*$-algebra technique are existing results, not claimed here as new; priority of this specific combination is not established. The finite list of labels is existential, not extracted numerically. Extending the argument to arbitrary nonpositive algebraic special algebras would require another way to force local real-linearity; Gleason positivity does not supply it. A minimum count in a language imposing only raw projection-valued products, or charging for all labels/linear coefficients, is likewise not claimed. The registry status remains \textbf{PARTIAL}, with this distinct rigorously specified subproblem proved.

\section{Classification, finite-dimensional phase structure and analytic types}
The Jordan--von Neumann--Wigner classification in Section~3 is
a full finite-dimensional simple classification, not a list of
candidate models. The real, complex and quaternionic matrix forms
and rank-two spin factors all have concrete special realizations,
whereas the Albert factor is exceptional. Direct sums account
for superselection-like decomposition. This structural theorem
does not decide equality of all polynomial identities in the
unbounded family, or the minimal data necessary to recognize
a factor type. It is also distinct from Jordan forms over
non-real fields and from classification of graded versions.

A second classification concerns the possible sequential products
on the \emph{same} finite-dimensional EJA ordered interval.
For the standard product
\[
a\star b=U_{\sqrt a}b
\]
the underlying Jordan algebra determines the square root and
quadratic map. But merely prescribing $p\star b=U_pb$ for
idempotents does not force this choice. Shen--Wu
\cite[Thm.~3.1]{J-SW} classify spectral-function products in
finite complex matrix intervals with modulus and commuting
projective multiplicativity conditions. Liu--Wu
\cite{J-LW} give the logarithmic-phase family
$a^{1/2+is}ba^{1/2-is}$, which has the same projection
compressions for every real $s$.

The independent, unpublished FRT013 research \cite{FRT013}
classifies the full convex-SEA expansions with prescribed sharp
compressions on every finite EJA, without first-coordinate
norm continuity or covariance. Its key theorem is as follows.
For an invertible positive $a$, put $M_a=U_{a^{-1/2}}L_a^\star$,
where $L_a^\star(b)=a\star b$ is extended positively and linearly.
The data must satisfy
\[
\begin{gathered}
M_a\in\operatorname{Aut}(J),\quad
M_a|_{\{b:[L_a,L_b]=0\}}=\mathrm{id},\quad M_1=\mathrm{id},\\
M_{\lambda a}=M_a\quad(\lambda>0),\qquad
M_{a\circ b}=M_aM_b\quad([L_a,L_b]=0,\ a,b>0).
\end{gathered}
\]
With support idempotent $p=s(a)$ and
$\widehat a=a+1-p$, the entire left operation is forced:
\[
L_a^\star=U_{\sqrt a}M_{\widehat a}.
\]
The necessity uses commutation with spectral idempotents, the
positive inverse $L_{a^{-1}}^\star$ and normalization to a
unital order automorphism. The converse is nontrivial: the
cocycle construction must ensure that equality of two sequential
products means ordinary Jordan operator commutation rather than
introducing extra S4 premises. For commuting data equality is
immediate. Conversely if $L_a^\star(b)=L_b^\star(a)$, the associative
trace inner product gives
\[
\langle a^2,b\rangle=\langle a,L_b^\star(a)\rangle
 \le \langle a,U_{\sqrt b}a\rangle
 \le \langle a,L_ba\rangle=\langle a^2,b\rangle.
\]
The first inequality uses the orthogonality of the phase
automorphism fixing $b$ and Cauchy--Schwarz; the second is the
Peirce eigenvalue calculation. Relative to a frame diagonalizing
$b=\sum_i\mu_i e_i$ the nonnegative difference is
\[
\tfrac12\sum_{i<j}(\sqrt{\mu_i}-\sqrt{\mu_j})^2\|a_{ij}\|^2.
\]
Equality eliminates all mixed off-diagonal terms between distinct
$\mu_i$, proving operator commutation. Corner consistency follows
from an invertible ratio that is the identity on the shared
corner; its phase fixes that corner pointwise. This supplies
commuting associativity even on singular supports, rather than
merely an invertible formula. The full verification of all
convex SEA laws and the factorwise parameter reduction is in
the companion proof report and the separately developed SEA
survey; the core mechanism is reproduced here.

Solving the remaining automorphism cocycle on each finite simple
factor gives the following exact list in FRT013:
\[
\begin{array}{ll}
\R,\ H_r(\R),H_r(\Hh)\ (r\ge3),\ H_3(\Oo)&\text{standard only}\\
H_r(\C),\ r\ge3&\text{one group character }\R\to\mathbb T\\
\R\oplus V,\ \operatorname{rank}=2&\text{homomorphism }\R\to O(\ell^\perp)
\text{ for each axis }\ell
\end{array}
\]
The rank-two orientation follows the choice of a signed
logarithmic eigenvalue ratio; reversing an axis reverses the
parameter. The rank-two spin factors include the quaternionic
and real bits, which are intentionally excluded from the
rank-at-least-three uniqueness conclusion. Finite products
separate into their factors. Crucially this is a finite-EJA
classification conditional on prescribed sharp action, not
the unrestricted convex-SEA carrier reconstruction theorem.
In general JBW algebras, FRT013 supplies a cutoff reconstruction
and an additional explicit unequal-limit phase criterion;
automatic admissibility of arbitrary phase families in all
infinite factors is not claimed. 
The independently checked general-JB supplement
\cite{FRT013JB} further removes the projection-density
requirement and the possible range gate, in the following exact
conditional sense. Let IC mean that ordinarily operator-commuting
positive invertible effects commute sequentially. In any unital
JB-algebra, a genuine convex SEA with prescribed sharp compressions
and IC has ordinary multiplication on every operator-commuting
pair, without assuming first-input norm continuity or closure
of commutants. Its invertible phase data have the same cocycle
properties displayed above. For an arbitrary such phase family,
define the invertible trial maps $L'_h=U_{\sqrt h}M_h$.
For $a\geq0$ let $h_n=\max(a,(2n)^{-1}1)$ in its continuous functional
calculus (pointwise maximum of scalar functions),
$p_n=1_{(1/n,\infty)}(a)$ in $J^{**}$ and
$f_n=f_n(a)$ in $J$, where $f_n(s)=0$ for $s\leq1/(2n)$, is $1$ for $s\geq1/n$, and affine between these endpoints.
Then the maps $X_{a,n}=U_{p_n}(L'_{h_n})^{**}$ and
$Y_{a,n}=U_{f_n}L'_{h_n}$ satisfy
\[
 X_{a,n}\longrightarrow\widetilde L_a,\qquad
 (Y_{a,n})^{**}\longrightarrow\widetilde L_a
\]
in operator norm. The common limit is positive and normal and
takes $1$ to $a$. On nested cutoffs the compressed maps agree;
uniform positive Peirce-tail estimates bound their differences
on effects by $n^{-1}+2n^{-1/2}$. The continuous-cutoff
maps $Y_{a,n}$ additionally give norm convergence inside $J$,
so no separate range assumption in the bidual is required.
Writing $L^\alpha_a=\widetilde L_a|_J$, the complete criterion
for this IC class is the cocycle data plus the explicit test
\[
   L^\alpha_a(b)=L^\alpha_b(a)\ \Longrightarrow\
       [L_a,L_b]=0 \qquad(a,b\in[0,1]),
       \tag{NS}
\]
where the $L$ on the right denotes ordinary Jordan multiplication.
The reconstructed maps then satisfy all stipulated SEA axioms.
A separating family of invariant associative traces makes NS
automatic, in particular in finite complex von Neumann algebras
including type $\mathrm{II}_1$ factors.
The proof uses a trace-form Peirce spectral-gap argument.
This general theorem is conditional on IC, not a proof of IC
for all projectionless JB-algebras; the NS test remains explicit
in the general nontracial setting. The complete proof is in the
separate supplement. 

\section{Atomicity, finite rank, completion and Banach versions}
A JB-algebra is a real Jordan Banach algebra with the
additional norm identities expressing positivity of squares.
The self-adjoint part of a $C^*$-algebra is a special JB
example, and bounded Jordan-subalgebra analogues include
infinite spin factors and exceptional sections. A JBW-algebra
is a JB-algebra that is a dual Banach space, with its canonical
predual and weak-star spectral theory. The complete projection
structure is much stronger than a norm-only JB carrier.
In particular a JB algebra may have too few projections for
spectral cutoff arguments on all effects. This is why
completing an arbitrary partial diagram into a JB algebra
and then assuming it is JBW is not permissible.

The comparison of Rickart and spectral Jordan structures
\cite{J-Geometry,J-SpectralOUS,J-SpectralResolution} isolates
when spectral covers and relatively complete subalgebras
exist. The Jordan analogue of the state Gleason problem also
requires exclusions of rank two or type $I_2$ depending on
the setting. Arzikulov \cite{J-AJWGleason} studies type-I AJW
factors and extension of finitely additive measures on
projections in a current preprint. His stated extensions
use classification and separation assumptions; the rank-two
spin classification itself is elementary and can be verified
without adopting the entire preprint.

For an arbitrary Hilbert-space spin factor $V=\R\oplus H$,
the algebra formula and spectral decomposition still have
two points for each nonscalar element. On the projection
structure every nontrivial projection is $p_e=(1,e)/2$ with
$\|e\|=1$. The orthogonal sums of nontrivial projections exist
only for antipodal pairs. Therefore a finitely additive projection
probability is exactly any function $\mu:S(H)\to[0,1]$ with
$\mu(-e)=1-\mu(e)$ (with the designated $0,1$ values).
Not all such functions have the affine shape $(1+\langle
f,e\rangle)/2$ for $f\in H$, $\|f\|\le1$. For instance
take a two-valued antipodal selector; it cannot be continuous
on the connected sphere when $\dim H\ge2$, whereas all affine
states are continuous. This direct rank-two calculation is
the precise obstruction to importing a projection-only
Gleason extension. It does not contradict the additive
state theorem on the full effect interval.

Geometric analysis of the interiors of cones gives further
information. Lemmens--Roelands--Wortel \cite{J-HilbertThompson}
classify Thompson metric isometries of positive invertible
JB cones and Hilbert projective isometries in the indicated
JBW cases by quadratic normalization, Jordan maps, inversion
and central sign alternatives. The exact formulas depend on
the metric and the hypotheses. Isometry of the entire cone
is not equivalent to matching finitely many pairwise distances
in a diagram.

\section{Decision problems, exact rank, and complexity}
For a \emph{fixed} EJA with a computable finite-dimensional structure
table, finite constraints involving polynomials, equalities,
inequalities and squared positivity have an exact semialgebraic
description. If all scalar data are real algebraic, quantifier
elimination decides feasibility. This gives a finite model
decision procedure and can certify nonrealizability at a
specified dimension. It does not decide all dimensions at once,
nor arbitrary Banach Jordan identities or abstract extension
to a Hilbert space.

For spin factors the problem simplifies to a rank-constrained
Gram matrix feasibility test. Write $p_i=(1,e_i)/2$ with
unit vectors $e_i$. The trace transition value is
$\operatorname{tr}(p_i\circ p_j)=(1+\langle e_i,e_j\rangle)/2$.
For given partial transition values $t_{ij}$, a spin-factor
model of vector dimension $d$ exists exactly when the Gram
matrix specified by $G_{ij}=2t_{ij}-1$, $G_{ii}=1$ admits a
positive semidefinite completion of rank at most $d$.
The forward direction forms the Gram; the reverse direction
factors it and recovers unit directions. Equality and
antipodality are $G_{ij}=\pm1$, so distinctness and forbidden
antipodality can be expressed by strict inequalities. Marked
state vectors inside the unit ball add diagonal constraints
$0\le G_{ss}\le1$. These are operational constraints, not a
claim that all graph PSD completions solve arbitrary Jordan
diagrams.

Laurent--Varvitsiotis \cite{J-LV} give bounded-rank completion
tools: clique-sum maximum by orthogonal alignment, treewidth
bound, forbidden minors for Gram dimension at most three
and four (the latter excludes $K_5,K_{2,2,2}$).
Eisenberg-Nagy--Laurent--Varvitsiotis \cite{J-NLV} prove
NP-hardness for the exact membership problem in the fixed-rank
elliptope ($k\ge2$), and for its convex hull. The distinction
between fixed vector rank and arbitrary PSD feasibility is
crucial. No claim of NP membership or dimension-free decision
follows. A chordal graph admits local clique Gram completion
by overlap alignment, as can be proved directly:

\begin{proposition}
For a chordal graph with a clique tree and prescribed
positive semidefinite real clique Gram matrices agreeing
on their separator submatrices, a completion of rank at most
$d$ exists iff every clique matrix has rank at most $d$.
\end{proposition}
\begin{proof}
Necessity is immediate by restriction. Factor each clique
Gram matrix in $\R^d$. On a shared separator, the two
families of vectors have exactly equal Gram matrices, so the
linear map matching separator vectors is a well-defined
isometry of their spans. Extend it to an orthogonal
transformation of $\R^d$ and use it to align the new
clique. Starting at a root and processing the clique tree,
running intersection ensures that every previously assigned
vertex in the new clique is in the separator. The result
has the specified full clique values, proving completion.
\end{proof}
This proof concerns all data housed in cliques. Additional
cross-clique inequalities can require compatibility of
relative orientations, not just the existence of arbitrary
local alignments. Multi-cycle local tests alone are
insufficient for fixed-rank operator models (see FRT012).
The symmetric-cone error-bound theory \cite{J-ErrorBounds}
gives quantitative estimates under facial reduction, including
square-root residuals for symmetric cone faces. It does not
turn exact fixed-rank feasibility into unconstrained
convex optimization.

\section{Categories, duality, and geometric representation}
Jordan systems admit several categorical formulations.
The opposite category of positive subunital maps between
the EJAs considered by Westerbaan--Westerbaan--van de Wetering
\cite[Thm.~40]{J-Pure} is a dagger effectus with filters,
corners and images; the pure positive maps have the designated
quadratic representation characterization. This result is
about the category of positive maps, with their special
definition of purity, not all completely positive maps on
an associative tensor extension. It provides an elegant
state-effect construction that encompasses exceptional
Jordan algebras at the single-system level.

The categorical cone approaches in \cite{J-WilceCat,J-PET}
emphasize different ingredients: symmetric monoidal structure,
dagger, isomorphism states, corners and compression. The
geometric Jordan-pair/triple representation \cite{J-Bertram}
translates linear/algebraic operations to intrinsic
projective geometry; the spectral and facial duality
\cite{J-Geometry} uses order projections and closed faces.
These distinct notions of duality do not imply a
single dual equivalence from all Jordan algebras to
all quantum logical structures. Only the objects and
morphisms in the respective theorems are covered.

Clerc \cite{J-RankinCohen} gives an example beyond probability
theory of how an EJA's conformal structure acts analytically:
the Rankin--Cohen bidifferential intertwining operators on
the tube domain of a simple EJA cone. Meng \cite{J-Meng}
uses the rank-one cone and conformal Lie algebra to realize
generalized Kepler systems. They illuminate the reach of
the cone geometry and representation theory, not a new
classification of quantum measurements.

\section{Relations to orthomodular, effect, and associative models}
An EJA provides sharp events through idempotents, a convex
effect interval $[0,1]$ and, by the standard quadratic maps,
a sequential effect algebra. The projection lattice of
a finite EJA is a complete orthomodular lattice under its
natural order; the interval of all effects is generally not
a lattice under that same order. Its ordinary order,
spectral order, and algebraic product must not be conflated.
\[
\begin{array}{ccccc}
\text{Jordan algebra} &\longrightarrow& \text{quadratic representation}
&\longrightarrow&\text{standard SEA}\\
\downarrow\ \text{idempotents}&&&&\downarrow\ \text{forget product}\\
\text{sharp event lattice} &\longrightarrow& \text{projection diagrams}
&\longrightarrow&\text{effect interval}.
\end{array}
\]
The arrows indicate concrete constructions and forgetful
steps, not embeddings of arbitrary OMLs into EJAs.
In particular a finite horizontal sum of sharp contexts has
no obligation to retain the Jordan product of a generating
family. The finite exceptional theorem above gives an
explicit demonstration of the resulting information loss.

Normal SEAs \cite{J-Normal} have Boolean, convex and purely
almost-convex types. This is not the same classification as
the Jordan--von Neumann--Wigner list. It operates in a
different signature with different completeness conditions.
An abstract SEA could lack even a linear carrier structure,
and an arbitrary convex ordered EA need not have the
symmetric cone required for an EJA. A Jordan
reconstruction must therefore justify its precise extra
assumptions, rather than infer them from a partial order.

\section{States: trace, cone duality and spin-factor probabilities}
A normalized state of a finite EJA is a positive linear functional
$\omega:J\to\R$ with $\omega(1)=1$. For the canonical trace inner
product the cone of squares is self-dual. Therefore there is a unique
density $\rho\in J_+$ of trace one with
$\omega(x)=\operatorname{tr}(\rho\circ x)$. Conversely every such
density defines a normalized positive functional. The primitive
idempotents are exactly the pure normalized densities: their rank-one
faces are rays; a state of rank greater than one has a nontrivial
spectral convex decomposition. This gives the standard Born rule
on a finite EJA. It does not assert a projection-only state on a
rank-two event logic always comes from such a density, as already
shown.

For a spin factor $V=\R\oplus\R^d$ it is useful to write all normalized
states without the trace convention:
\[
\omega_f(s,x)=s+\langle f,x\rangle,\qquad \|f\|\le1.
\]
Positivity on the Lorentz cone follows by Cauchy--Schwarz.
Conversely, every state is linear and has coefficient one on the
scalar coordinate, and positivity on $(1,\pm e)$ for every unit
$e$ yields $\|f\|\le1$. Pure states correspond to the unit sphere.
For $p_e=(1,e)/2$ the expectation is $(1+\langle f,e\rangle)/2$.
Taking $f=e$ gives probability one; antipodal vector gives zero.
This elementary formula is a fully characterized family of
linear states, rather than the arbitrary finitely additive
projection probabilities of the previous chapter.

More generally, the spectral decomposition of a state
$\rho=\sum_i\lambda_i p_i$ in an EJA gives a probability vector
$\lambda_i\ge0$, $\sum_i\lambda_i=1$. The eigenvalues, counted
with multiplicity, are invariant under frame choice.
Harremo\"es \cite{J-EntropySpectral,J-SuffCausality} defines
spectral entropy and divergence in this setting. The
identification of entropy via different decompositions uses
majorization and the spectral structure, not arbitrary
decomposability of a convex state space. In generalized
probabilistic theories, the additional state-space conditions
and the meaning of fine-grained measurement must be specified
\cite{J-ThermoEntropy,J-ThermoStructure}. The operational
reconstructions of the previous chapters determine exactly
which such convex spectral decompositions may arise from an
EJA.

\section{Probability: transition matrices, majorization, and native field}
For two primitive Jordan frames $(p_i)_{i=1}^r$ and $(q_j)_{j=1}^r$
the overlap matrix $T_{ij}=\operatorname{tr}(p_i\circ q_j)$ is
doubly stochastic, because all entries are nonnegative and both
frames sum to the unit. In a complex matrix algebra this becomes
the squared moduli of a unitary matrix. For a real matrix algebra
it becomes the squared entries of an orthogonal matrix; the
two classes of matrices are not equal. On a quaternionic matrix
algebra a quaternionic unitary governs the overlaps. In the
Albert case a general associative unitary matrix description
is not available.

For a state density $\rho=\sum_j\lambda_j q_j$, the outcome
distribution in frame $(p_i)$ is $T\lambda$ and is majorized by
$\lambda$. By Birkhoff's theorem it is a convex combination of
permutations of the eigenvalue vector. Thus any concave
symmetric entropy-like function increases under a sharp frame
measurement when comparing the spectral distribution of the
input state to the measurement's outcome distribution.
The positive-map analogue is Gowda's
\cite[Thm.~6]{J-GowdaPositive}: a doubly stochastic Jordan map
produces a majorized output; the reverse pointwise orbit
characterization holds in simple EJAs and $\R^n$, not every
non-simple EJA. The pointwise orbit equality does not say that
every doubly stochastic map is globally a convex combination
of automorphisms. Gowda's Theorem~9 gives such a stronger
statement for the Lorentz spin factor.

The spectral majorization literature supplies powerful
dimension-sensitive tools. Gowda--Jeong \cite{J-MajorLinear}
construct a least weak-majorization vector for the action
of a linear map on all eigenvalue vectors and identify it
for positive maps. Peirce Schur multiplication by a correlation
matrix is doubly stochastic and majorizes the output in the
appropriate direction \cite{J-MajorSchur}; the converse
requires simplicity in their theorem. Tao--Jeong--Gowda
\cite{J-MajorLog} derive log-majorization of positive quadratic
products and a generalized spectral H\"older inequality;
Gowda's earlier \cite{J-Holder} treats the one-norm and
interpolation framework. These proofs compare eigenvalues
and Peirce components without assuming a global matrix
embedding, so they apply to the exceptional EJA subject to
their stated assumptions. In the larger category of
hyperbolic polynomial systems, Jeong--Gowda--Shukla
\cite{J-Hyperbolic} characterize operator doubly stochastic
maps through preservation of e-doubly stochastic tuples.
That result extends a Jordan spectral mechanism to other
cones; it is not a characterization of all such cones as
symmetric Jordan cones.

A further rigidity mechanism is Gowda's Korovkin-type
theorem \cite[Thm.~4.2]{J-Korovkin}. Let a positive map
fix the unit, a diagonally simple spectral element $p$ and
its square. In the spectral frame of $p$, the matrix of
diagonal overlaps is stochastic, and its rows fix the first
and second moments of the distinct eigenvalues. Each row is
a probability vector with variance zero and hence is the
corresponding unit row. Positivity forces all off-diagonal
components of each image of a primitive projection to vanish
when its diagonal data vanish outside that projection.
Thus the map and its adjoint fix the spectral frame
pointwise. They need not fix all off-diagonal elements of
the EJA. This makes a useful finite test for frame rigidity,
not a test of full dynamics.

\subsection{Native field versus unbounded realification}
If the target is allowed larger real dimension then a field
obstruction based only on replacing $\C$ by $\R$ can disappear.
For a Hermitian complex matrix $A=B+iC$,
\[
A\longmapsto\begin{pmatrix}B&-C\\C&B\end{pmatrix}
\]
is its realification. This preserves unit and Jordan product
because it represents the associative algebra over the real
numbers. Quaternionic Hermitian matrices similarly act
faithfully on the realification of a quaternionic Hilbert
space by left multiplication. The native ranks and trace
normalizations change in such maps; therefore hypotheses
on native rank, dimension or multiplicity are indispensable
in a field-separation theorem.

For native rank two the spin-vector dimensions (excluding the scalar coordinate) of $H_2(\R)$,
$H_2(\C)$ and $H_2(\Hh)$ are $2,3,5$. An elementary four-cycle
of inner-product constraints detects the difference between
the first two:
\[
\langle e_1,e_2\rangle=\langle e_2,e_3\rangle
=\langle e_3,e_4\rangle=0,\qquad
\langle e_4,e_1\rangle=1/2 .
\]
In a plane $e_3$ must be parallel to $e_1$, because both are
unit vectors orthogonal to $e_2$. Hence $e_4$ must be
orthogonal to $e_1$, a contradiction. In $\R^3$ take the
first three standard basis vectors and
$(1/2,\sqrt3/2,0)$. Each proper path in the cycle admits
a planar realization under its edge constraints only, by
choosing each successive unit vector with the prescribed
overlap. This does not automatically preserve all globally
distinct labeled complementary projections: a path of two
orthogonal constraints may force parallel or antiparallel
directions in the plane. Accordingly this is a transition-only
native-rank separation example and not an exact minimal
faithful diagram theorem.

\section{Measurement: quadratic compressions and phase ambiguity}
For a projection $p$ in an EJA and positive density $\rho$,
$U_p\rho$ is positive, has trace
$\operatorname{tr}(U_p\rho)=\operatorname{tr}(p\circ\rho)$,
and is supported in the Peirce-$1$ corner. Thus if the probability
is nonzero, the normalized state after the ideal sharp
measurement is
\[
\rho_p=\frac{U_p\rho}{\operatorname{tr}(p\circ\rho)}.
\]
In the primitive case the corner is one-dimensional, and
$\rho_p=p$. This is the Jordan version of the sharp
L\"uders update. MacGregor \cite[Prop.~8.10]{J-MacSeq} derives
the resulting Markov-chain expression for complete primitive
frame sequences. It can also be calculated directly.
For a sequence of primitive outcomes $p_{i_1}^{(1)},\ldots,
p_{i_m}^{(m)}$ measured successively starting from $\rho$,
\[
\mathbb P(i_1,\ldots,i_m)
 =\operatorname{tr}(\rho\circ p_{i_1}^{(1)})
 \prod_{k=1}^{m-1}\operatorname{tr}
 (p_{i_k}^{(k)}\circ p_{i_{k+1}}^{(k+1)}).
\]
Every nonzero intermediate branch resets to the corresponding
primitive, so the product follows by the conditional
probability chain rule; branches of zero probability vanish.
For the maximally mixed $\rho=1/r$, the initial factor is
$1/r$. Consequently the three exactly matched Albert and
complex qutrit frames of FRT014 have the same complete
primitive-frame sequence probabilities in this regime.
This equality does not cover an arbitrary coarse two-outcome
measurement, phase-sensitive state, or finite Jordan
computation. In particular it cannot invalidate the
exceptional multiplication witness.

For unsharp effects one chooses an update. The standard
quadratic product $U_{\sqrt a}$ is a natural order-positive
map; the full phase classification in Section~11 shows why
it is not always uniquely specified by sharp compression and
the convex SEA axioms. Extra assumptions such as
first-coordinate continuity plus order automorphism
covariance, or universal filters/corners, can restore
uniqueness in designated settings (see \cite{J-Three,J-Pure,J-PET}).
On rank-two spin intervals one may have independent phase
homomorphisms about spectral axes. These are not arbitrary
physical channels on a chosen complex embedding, since
complete positivity may forbid an otherwise valid positive
Jordan endomorphism.

Nonselective measurement in a finite-dimensional standard
Jordan interval also exhibits a precise Peirce relation:
for a full frame $(p_i)$ the map
$D(x)=\sum_i U_{p_i}x=\sum_i\lambda_i p_i$, where $\lambda_i=\tr(p_i\circ x)$ for primitive frame projections, on the frame
diagonal components is a positive unital projection and
deletes off-diagonal components. Its spectrum on the Peirce
decomposition is zero on mixed spaces and one on diagonal
spaces. Thus $D(x)=x$ iff $x$ is in the frame span. When the
inputs are coarse idempotents, the surviving blocks have
larger corner spaces, and the criterion should be stated as
block diagonality, not scalar diagonal form.

\section{Composition: Jordan tensors and exact local charts}
Hanche--Olsen's theorem as explained by Barnum--Wilce
\cite{J-BW} makes the role of the complex qubit exact:
a JB-algebra $J$ admitting the specified compatible
Jordan product on $J\otimes H_2(\C)$, with the two mixed
multiplication identities on the unit-factor embeddings,
must be self-adjoint part of a complex $C^*$-algebra.
The identities are
\[
(a\otimes1)\circ(b\otimes v)=(a\circ b)\otimes v,
\quad
(1\otimes v)\circ(a\otimes w)=a\otimes(v\circ w).
\]
The factorizably HSD and locally tomographic theory
characterization requires both closure of composites and
presence of a qubit. It is not a theorem that every
probabilistic Jordan algebra can be paired with a
qubit in that way.

Barnum--Graydon--Wilce \cite[Thms.~4.12,4.15, Cor.~4.16]{J-BGW}
derive the structure of their defined dynamical composites.
For simple nontrivial local factors, their product-frame
projections have the same central cover by symmetry
transport. Thus in each nonzero simple composite component
there are at least four pairwise orthogonal nonzero
projections, since each individual rank is at least two.
Every such component has rank at least four and is therefore
special (indeed universally reversible under their theorem).
This gives the obstruction to an exceptional factor with
a nontrivial partner in their framework. The universal
tensor product of special Jordan factors then bounds the
possible composites as direct summands. Their categories
also allow composites that are not locally tomographic;
an extra classical bit can appear in the composite of
complex systems in the designated universally embedded
setting. None of these assertions is a general impossibility
of constructing any composite involving Albert under weaker
definitions.

For real matrix quantum models, dimension counting gives a
transparent reason for failure of local tomography for the
usual native real tensor. Two real qubits have observable
dimension $3$ each; their real matrix composite $H_4(\R)$
has dimension $4\cdot5/2=10$, not $3\cdot3=9$.
All simple tensor observables are real symmetric-factor
products, so their span has dimension nine and does not
determine the entire ambient state. A distinguishing
one-dimensional direction can be computed as a tensor
of two real antisymmetric matrix factors; their tensor
is real symmetric and orthogonal to all symmetric-factor
products. Adding a sufficiently small multiple to the
maximally mixed density yields distinct positive densities
with equal simple product expectations. The complex case
has the matching dimension $4\cdot4=16$ for two qubits.
This is a model-specific comparison, not a general proof
that every real composite is nonlocally tomographic.

\subsection{Exact separator transport and its limits}
The private FRT012 theorem \cite{FRT012} concerns fixed unital
faithful representations $\rho_v:A_v\to B(H)$ of
specified complex $C^*$ local algebras with shared unital
edge algebra inclusions $\iota_{uv,u},\iota_{uv,v}$. Put
$G=U(H)$ and
\[
S_{uv}=\{t\in G:\rho_u(\iota_{uv,u}(d))
=t\rho_v(\iota_{uv,v}(d))t^*\quad \forall d\in D_{uv}\}.
\]
The simultaneous representation is exactly the compatible gauge
tuple $g_u^{-1}g_v\in S_{uv}$ (within fixed local unitary
equivalence classes). At an eliminated vertex $v$ with two
surviving neighbors $a,b$, the new set is
\[
S_{ab}\leftarrow S_{ab}\cap S_{av}S_{vb}.
\]
This relation is exact: given residual gauges satisfying
the intersection, choose $g_a^{-1}g_b=tu$ with
$t\in S_{av},u\in S_{vb}$ and restore $g_v=g_at$.
Conversely every full assignment yields that factorization.
Iterating fill-in of a width-two ordering gives an exact
base feasibility criterion. For an endpoint comparison add
one endpoint to the bags along a connecting path of a tree
decomposition; this increases width by at most one. Exact
existential projection of the joint separator relations
computes the transport between endpoints at width at most
three. This is not independent cycle feasibility.

For an identified cross nonorder $P\nleq Q$, intersect the
endpoint transport with the set of relative unitaries
satisfying $(1-t\rho_v(Q)t^*)\rho_u(P)\ne0$.
For a finite family of such comparisons and arbitrary
fixed reference classes add all comparisons to the
interaction graph, and eliminate using their joint
relations. If the references are stable (every nonempty
finite direct sum of copies unitarily equivalent to the
reference), separate endpoint queries suffice: one
faithful full model per comparison and their finite
orthogonal direct sum preserve each of the desired
nonorders. Fixed finite ranks are not preserved by this
amplification. The report also gives a width-two genuine
Boolean-block theta obstruction with individually feasible
simple cycles but no simultaneous model at the prescribed
ranks; the abstract diagram has a faithful realization
at different ranks. Thus neither bounded width nor
separate cycle tests alone justify unconditional
Jordan gluing. All of these are exact set-theoretic transport
claims; an arbitrary unitary group's set operations are
not assumed effectively computable.

The above method is valuable for associative special
model charts. Extension to native Jordan charts would
require a common ambient Jordan space and the appropriate
automorphism group acting on embeddings, with positivity
and product relations of the entire diagram retained.
Replacing arbitrary local Jordan algebras by an associative
envelope deletes the possibility of exceptional factors.
The exact group-theoretic elimination nevertheless
isolates the appropriate transport invariant in any
specified homogeneous-model class once the correct
local representation conditions are established.

\section{Quantum information, positivity resources, and estimation}
Positive transformations on Jordan cones capture
conditional effects and single-system statistical maps.
Complete positivity is an extra condition relative to
an associative tensor extension. St{\o}rmer's theorems
\cite{J-StormerAtomic,J-StormerDecomp} characterize atomic
positive projections in the trace-preserving finite
matrix setting by nonreversibility of their Jordan range,
and decompose positive maps into maximal decomposable
part plus a bi-optimal atomic remainder. The mechanism
uses compactness/maximality and spin-system structure,
not an assertion that every positive map is a channel.
The spin-chain setting is an application of
this distinction; the algebraic result is already
substantive without a choice of physical implementation.

Spin factors also support exact parameter estimation.
For a smooth statistical model contained in a concrete
spin factor, Yamagata \cite[Thm.~1]{J-SpinFisher}
computes the complete attainable single-copy normalized
Fisher-information region, at a parameter point with
positive definite symmetric logarithmic derivative Fisher
matrix $J$:
\[
\{J^{-1/2}F[M]J^{-1/2}:M\text{ finite-outcome POVM}\}
=\{K=K^{\mathsf T}\succeq0:\operatorname{tr}K\le1\}.
\]
The weighted covariance optimum is achieved by
randomized spectral measurements of appropriately
normalized SLD directions. The key geometric mechanism
is a positive orthogonal projection onto the spin-factor
subspace preserving probabilities, with its two-eigenvalue
structure imposing a trace tradeoff. This is a finite
single-copy local estimation result; it does not bound
arbitrary collective quantum procedures or imply a
complexity separation.

In spectral quantum information the Schur concavity of
entropy, majorization, and transition matrices identify
which reversible and irreversible operations can
transform spectra. Harremo\"es \cite{J-EntropySpectral,J-SuffCausality}
uses generalized entropy and information divergence in
spectral sets and EJAs. Krumm--Barnum--Barrett--M\"uller
\cite{J-ThermoStructure} study operational thermodynamic
entropy with explicit projectivity and mixing postulates.
These are informative constraints beyond the mere
existence of an EJA algebraic carrier. The log-majorization
and spectral norm results of \cite{J-MajorLog,J-Holder}
give independent quantitative control of Jordan products.
Spectral function optimization in EJA cones
\cite[Thm.~17]{J-SpectralFunctions} transfers generalized
subdifferential information from symmetric eigenvalue
functions to shared-frame subdifferentials. Again, the
optimization theory is not a complexity lower bound for
quantum algorithms.

Finally no-third-order interference distinguishes a
family of near-quantum theories but does not by itself
single out complex quantum mechanics. The explicit
operational purity frameworks \cite{J-InterferencePurity}
and energy-observability framework \cite{J-InterferenceSingle}
have additional conditions. Exceptional Jordan
systems have a meaningful single-system transition calculus
but can be excluded by certain compositional hypotheses.
This combination illustrates the chief lesson of
Jordan-algebraic quantum information: single-system
measurement statistics, algebraic dynamical structure, and
the availability of appropriate composites are distinct
tests with distinct consequences.

\section{Research problems: separating operational and algebraic rigidity}
The following problems concern specifically stated mathematical objects,
not interchangeable conjectures about quantum theory. The known
boundaries in the preceding chapters are part of the specification.

\begin{problem}[The size of exceptional operation certificates]
For finite lists of primitive idempotents in the Albert algebra
whose entire pairwise transition table is reproduced faithfully by a
special EJA, allow rational linear combinations without cost and
count elementary binary Jordan multiplications. Determine the minimum
number needed in a straight-line certificate of incompatibility with
every special EJA, with a precise convention for shared subexpressions
and marked equation constraints. One may first restrict to the
four-seed configuration in Section 10. The explicit twenty-nine multiplication certificate above gives an upper bound for that transition-faithful four-seed presentation. The later one-gate construction solves the positive minimum for the larger language with arbitrarily many marked projection labels and free specified linear dependencies; it neither minimizes the original projection-only extension nor preserves numerical transitions. The later v0.4 theorem removes the separate linear constraints in the base in the positive-special normalized category, still permitting a specified linear expression as the single product output. It extracts a finite marked diagram without an explicit label count. The raw idempotent-output and unrestricted nonpositive special cases remain open. The two-associative-subalgebra and
three-projection results \cite{J-ShirshovJB} give genuine generation
obstructions but do not yield a gate-count lower bound. A possible
approach is to enumerate the Peirce types reachable with a given
multiplicative budget and establish an associative model for every
smaller constraint system; such an approach must handle unrestricted
linear combinations rather than only a finite syntax sample.
\end{problem}

\begin{problem}[Native transition diagrams beyond pairwise data]
For prescribed doubly stochastic cross-frame transition matrices of three
orthogonal primitive frames of rank three, together with a specified
finite set of zero-overlap or equality constraints, characterize
simultaneous realizability in the real, complex, quaternionic and
Albert rank-three models respectively. A cross-frame matrix need not be symmetric or positive semidefinite; the full block Gram matrix of all marked primitive idempotents must be positive semidefinite. The single-pair doubly stochastic constraints are necessary but not generally sufficient;
the explicitly matched exceptional and complex configuration above
shows that pairwise data alone need not distinguish special from
exceptional multiplication. The first subproblem is classification of feasible triples when two transition matrices are flat and the remaining one has a prescribed zero pattern. The rank-three cases over all four native fields are settled below for zero patterns, with no assertion of full numerical classification. A proof of that remaining numerical problem should use exact projective-frame coordinates and eliminate phase parameters with an explicit consistency condition. Merely
testing real algebraic feasibility does not give a structural
classification or a field-separation criterion.
\end{problem}

The following result, proved in the independently checked private supplement \cite{RP2proof}, gives the exact support classification. The two cross-frame tables with the common frame $A$ are stipulated to be flat, and no other equality or nonorder beyond the support requirement is imposed. In particular $B$ and $C$ may coincide.
\begin{theorem}[Two flat rank-three overlap tables]
There are exactly the following possibilities:
\[
\begin{array}{c|l}
J&\text{supports of }T(B,C)\\\hline
H_3(\R)&\text{no triple}\\
H_3(\C)&\text{full, permutation}\\
H_3(\Hh),\ H_3(\Oo)&
\text{full, one missing entry, singleton plus full }2\times2\text{ block, permutation}.
\end{array}
\]
\end{theorem}
\begin{proof}
In the associative matrix models, use an orthonormal basis for each frame and the squared norms of the entries of the relative unitary matrix. Choose the coordinate frame for $A$ (orthogonal, unitary, or quaternionic-unitary normalization). In the real case two flat bases would require a real orthogonal matrix with every entry $\pm1/\sqrt3$. Two distinct rows then have inner product an odd integer divided by three, never zero, so there is no flat pair.

\paragraph{A support restriction for any real, complex or quaternionic unitary of size three.}
Regard the nonzero entries as a bipartite support graph on the three rows and three columns. All degrees are positive by unitarity. A degree-one row has its only entry of unit norm, so that column has degree one, and the matching edge forms an isolated component; the same argument applies to a degree-one column. If the support is connected, all degrees are at least two. Two zeros must therefore occur in different rows and different columns, and those two rows share exactly one nonzero column. Their inner product consists of one nonzero product, impossible over each of the division algebras under consideration. Thus the support is full or has exactly one missing entry. If disconnected, the row and column sets of each connected component have the same size: after permutation the rectangular component block must be both an isometry and a coisometry, hence square. The only partitions of size three are $1+2$ and $1+1+1$. A connected unitary block of size two has no zeros (otherwise a degree-one row forces disconnection). This proves the four listed possibilities as a necessary restriction.

\paragraph{Complex case.}
Write $\omega=\exp(2\pi i/3)$ and $F=(\omega^{rs}/\sqrt3)_{r,s=0}^2$. Every complex unitary with entries of modulus $1/\sqrt3$ is equivalent to $F$ by row and column phases and permutations (see Brierley--Weigert--Bengtsson \cite[Section 2.2, equation (6)]{RP2BWB}). Indeed dephase its first row and first column so their entries are all $1/\sqrt3$. The sum of the entries of any other row must vanish, and three unimodular complex numbers with one equal to one have sum zero iff the other two are $\omega,\omega^2$ in either order. Orthogonality of the two remaining rows forces the opposite ordering. This is precisely the Fourier matrix after a permutation. This elementary proof needs no general classification theorem for Hadamard matrices.

Set $B=F$ by a monomial change of coordinates preserving $A$ as a frame. The equivalent form for $C$ is $D P F P' D'$ with diagonal unitaries $D,D'$ and permutation matrices $P,P'$. Every permutation of the rows indexed by $\mathbb Z/3\mathbb Z$ is an affine permutation $r\mapsto ar+b$ with $a\in\{1,2\}$. Applying this to the Fourier rows permutes its columns and gives column phases. Thus, after permitted column operations on $C$, write $C=DF$. Its relative matrix $F^*DF$ is circulant with coefficients
\[
 c_k=\frac13\sum_{r=0}^2 d_r\omega^{rk},\qquad d_r=D_{rr}\in\mathbb T.
\]
If any $c_k=0$, the three unit complex numbers in the sum are equilateral:
after multiplying by $\bar d_0$ they are $1,\omega,\omega^2$ or $1,\omega^2,\omega$. Therefore $d_r=d_0\omega^{tr}$ for a fixed $t\in\mathbb Z/3\mathbb Z$. Exactly one Fourier coefficient is then nonzero, with unit norm, and $F^*DF$ is monomial. Otherwise every coefficient is nonzero and the support is full. Both possibilities occur: use $C=B$ for permutation, and $D=\operatorname{diag}(1,1,\omega)$ for full (the diagonal phases are not a scalar times a character). This proves the complex classification.

\paragraph{Quaternionic constructions.}
Let $i,j$ be orthogonal imaginary quaternion units, and put $\omega_i=(-1+\sqrt3 i)/2$, $\omega_j=(-1+\sqrt3 j)/2$. Let $F_i=(\omega_i^{rs}/\sqrt3)_{r,s=0}^2$ and choose $B=F_i$. The complex constructions remain valid and realize full and permutation support.

For singleton plus full two-by-two block, let
\[
 C=F_i\operatorname{diag}(1,U),\qquad
 U=\frac1{\sqrt2}\begin{pmatrix}1&j\\j&1\end{pmatrix}.
\]
The block $U$ is unitary because $j^*=-j$ and $j^2=-1$. Products preserve unitarity and $B^*C=\operatorname{diag}(1,U)$. Every coordinate of each of the last two columns of $C$ is a sum of a complex entry and another complex entry times $j$, divided by $\sqrt2$. The real Euclidean subspaces $\C_i$ and $\C_i j$ of $\Hh$ are orthogonal, so its squared norm is $(1/3+1/3)/2=1/3$. The first column is flat as well.

For one missing entry take $C=\operatorname{diag}(1,\omega_j,\omega_j^2)F_i$. This is unitary, and every coordinate has squared norm $1/3$. The relative entry at row $n$ and column $m$ is exactly
\[
 (B^*C)_{nm}=\tfrac13\left(1+\omega_i^{-n}\omega_j\omega_i^m
                  +\omega_i^{-2n}\omega_j^2\omega_i^{2m}\right).
\]
For explicit verification put $a=\omega_i$, $q=\omega_j$. Since $ja^r=a^{-r}j$, writing $q^r=\cos(2\pi r/3)+j\sin(2\pi r/3)$ gives
\[
 3(B^*C)_{nm}=
 \sum_{r=0}^2\cos(2\pi r/3)a^{(m-n)r}
 +\left(\sum_{r=0}^2\sin(2\pi r/3)a^{-(n+m)r}\right)j .
\]
The two summands are orthogonal real subspaces. The cosine sum is zero when $m-n=0$ modulo three and is $3/2$ otherwise. The sine sum is zero when $n+m=0$ modulo three and has norm $3/2$ otherwise (discrete Fourier sums of sine). Squaring and dividing by nine yields
\[
 T(B,C)=\begin{pmatrix}
 0&1/2&1/2\\
 1/2&1/4&1/4\\
 1/2&1/4&1/4
 \end{pmatrix}.
\]
The support has one zero, as required. These explicit four examples and the general support restriction exhaust the quaternionic possibilities.

\paragraph{Albert case.}
For necessity it suffices to examine the two frames $B,C$, independent of $A$. Let $K$ be the unital Jordan subalgebra generated by their elements in $J=H_3(\Oo)$. The two diagonal algebras spanned by the frames are associative Jordan algebras. Equivalently each frame lies in the unital algebra generated by one element with distinct real eigenvalues, by real Lagrange interpolation. Hence $K$ is generated by two elements together with the unit and is special by Shirshov--Cohn; the stronger JB-algebra version for two associative subalgebras is Roelands--Tiersma \cite[Theorem 1.1, proof Theorem 3.1]{J-ShirshovJB}. Since $K$ is a finite-dimensional unital subalgebra of an EJA with the restricted associative positive inner product, it is itself an EJA. A frame of three ambient primitive idempotents contained in $K$ is still a frame of primitive idempotents in $K$. More generally every family of pairwise orthogonal nonzero idempotents of $K$ is such a family in $J$, so its size cannot exceed the ambient rank three. Therefore the intrinsic rank of $K$ is exactly three and every primitive idempotent of any full frame in $K$ has ambient rank one (the three ambient ranks are positive integers summing to three). Conversely every primitive of $K$ belongs to a full frame, by the EJA spectral and Peirce theory. The canonical trace of $K$ consequently equals the restriction of the ambient trace, by diagonalization in a $K$-frame. Thus the transition matrix computed in $K$ is exactly the original one.

By the finite-dimensional Euclidean Jordan classification (Jordan--von Neumann--Wigner, see the standard account \cite{FK}), a special EJA of total rank three is either simple $H_3(\R)$, $H_3(\C)$ or $H_3(\Hh)$, or a rank-two spin factor plus a scalar, or the three-scalar algebra. In the simple cases the above general support restriction applies. In a rank-two spin factor plus a scalar each primitive frame contains precisely the scalar idempotent and two complementary rank-one spin idempotents. After permutation the relative transition table splits off an isolated singleton, and the remaining doubly stochastic $2\times2$ block is either full or a permutation matrix. In the three-scalar case it is permutation. This proves necessity for the Albert model, without assuming a matrix realization of the entire exceptional algebra. For sufficiency the standard associative quaternionic subalgebra $\Hh\subset\Oo$ gives a unital Jordan embedding $H_3(\Hh)\subset H_3(\Oo)$, preserving the rank-three frames and canonical trace. Each example above is therefore an Albert example. This concludes the proof.
\end{proof}
\paragraph{Research boundary.}
The result determines only zero patterns for the remaining pair when two cross tables are flat. It neither classifies all numerical values of the third table nor arbitrary simultaneous rank-three frame triples with nonflat overlap data. Allowing additional required distinctness between all cross-frame primitive labels would remove permutation and singleton-block examples; that is a different question. The theorem uses the established two-generator speciality theorem, the Jordan--von Neumann--Wigner classification and elementary unitary calculations. Chterental--\v{D}okovi\'c \cite[Sections 4--5]{RP2CD} classify quaternionic Hadamard matrices of order at most four and study qustochastic matrices and sets of mutually unbiased bases. The present support question concerns two separate flat overlaps with one common frame, not the requirement that all three overlaps be flat. A targeted search has not established priority for this precise combined zero-pattern statement; no priority claim is made.

\begin{problem}[Jordan gluing with native factors]
Fix a finite family of simple EJAs equipped with marked
associative subalgebras and injective unital Jordan identifications
on prescribed intersections. Characterize when there exist faithful
unital Jordan embeddings into one EJA respecting every overlap
and explicitly required distinction of marked elements.
The common-Hilbert separator transport theorem in Section 19
supplies a criterion for fixed local associative representations and
a bounded-width auxiliary diagram, not this native Jordan problem.
The problem includes compatibility of spin and exceptional factors
with marked frame inclusions. One approach is to classify allowable
Peirce bimodule data along each overlap and identify the invariant
of products of transition maps around cycles. Any proposed
construction must verify positivity, the unit, the Jordan identity,
injectivity and every imposed equality simultaneously; a compatible
family of scalar states need not furnish such embeddings.
\end{problem}

\begin{problem}[Sequential phase rigidity beyond dual algebras]
Let $J$ be a unital JB-algebra with its fixed convex effect interval.
Classify additive-in-the-second-variable sequential products satisfying
the SEA axioms with the canonical compressions at all available
projections. In finite-dimensional EJAs the phase classification above
gives an exact description, and the general JB supplement establishes continuous-cutoff reconstruction without a range gate under condition IC. The residual question is whether every stipulated convex SEA on a projectionless JB-algebra satisfies IC, or whether a counterexample exists. Separately determine when the explicit NS test is automatic for phase data without a separating family of invariant associative traces. These are distinct obligations; the norm-limit existence and range assertion are no longer open in the IC class.
\end{problem}

\begin{problem}[Exact restrictions of finite Jordan state models]
Given an abstract finite partial event diagram and a finite family of
scalar states, distinguish faithful event representation, exact
probability representation, and faithful Jordan multiplication of
any additional marked products in a simple EJA of specified rank
and type. In particular, determine the least carrier rank in the native quaternionic family for realizable diagrams when the embedding must preserve specified event sums and nonorders. For the simple Albert algebra the rank is always three: the corresponding problem is feasibility and structural obstruction in that fixed exceptional factor, not minimization over varying exceptional ranks. Linear state-cone feasibility is only a scalar
criterion. Finite-dimensional semialgebraic methods decide fixed
native algebraic feasibility with exact coefficients (Section 13),
but do not provide a rank-independent structural bound.
A useful theorem would identify a uniformly bounded native
realization size or a family exhibiting an unbounded minimum,
with all constraints and the chosen type held fixed.
\end{problem}

\begin{center}
\small
\begin{tabular}{p{.22\textwidth}p{.32\textwidth}p{.33\textwidth}}
\toprule
Question&Established boundary&Missing implication\\
\midrule
Speciality witnesses&Three-context transition-faithful witness; 29-gate bound; conditional minimum one in expanded linear language; positive-special base without separate linear equations&
Raw idempotent-output or nonpositive target minimum; fixed transition-faithful language\\
Native transition data&One pair gives stochastic overlaps; all-field third support with two flat pairs classified&Full numerical and general triple feasibility\\
Pasting&Fixed-chart unitary transport has separator criteria&
General native Jordan embeddings with exact overlaps\\
SEA phase structure&Finite EJA classification; JB IC criterion&
Automatic IC and residual NS test\\
Representation rank&Fixed-size semialgebraic feasibility&
Quaternionic rank bounds; fixed Albert feasibility\\
\bottomrule
\end{tabular}
\end{center}

\section{Conclusion}
Jordan theory connects ordered events, nonassociative identities,
spectral convexity and quantum measurements without identifying
these levels. Its sharpest comparisons use concrete invariants:
Peirce multiplication and specialty identities, homogeneous self-dual
cones, projection-space reconstruction under factor restrictions,
transition probabilities and compression maps, and tensor-product
conditions. Each admits a different notion of faithful representation.
The exceptional triple-frame example proves that exact transition
data can survive while multiplication fidelity fails. The
finite-dimensional sequential classification illustrates that even
a fixed ordered interval need not by itself fix the product.
These two results, with their limitations, motivate the research
problems above. Neither ordinary Jordan classification nor
local simulation of probability tables settles arbitrary
orthomodular or effect-algebra embedding problems.

\end{document}